\pdfoutput=1
\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\makeatletter
\def\paragraph{\@startsection{paragraph}{4}\z@{.65\linespacing\@plus.2\linespacing}{-.5em}{\normalfont\bfseries}}
\makeatother

\setlist[itemize]{leftmargin=*,itemsep=3pt,topsep=4pt}
\setlist[enumerate]{leftmargin=*,itemsep=3pt,topsep=4pt}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Disconnected Seven-Vertex Thresholds, CAT(0) Euclidean-Cone Separations, and Formal Certificates for Simultaneous Tripod Covers of Ptolemaic Graph Relaxations},
  pdfauthor={Justin Bronder}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{problem}[theorem]{Open Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\COP}{\mathcal{COP}}
\newcommand{\CAT}{\mathrm{CAT}(0)}
\newcommand{\BPZ}{B_{\mathrm{PZ}}}
\newcommand{\kCAT}{\kappa_{\mathrm{CAT}(0)}}

\title[Disconnected Seven-Vertex Thresholds for Tripod Covers]{Disconnected Seven-Vertex Thresholds, CAT(0) Euclidean-Cone Separations, and Formal Certificates for Simultaneous Tripod Covers of Ptolemaic Graph Relaxations}

\author{Justin Bronder}
\address{Corabo Inc., San Jose, CA, USA (ORCID: 0009-0006-0452-8314)}
\email{bronder@corabo.com}
\date{December 31, 2026}

\begin{document}

\begin{abstract}
For a nonnegatively edge-weighted graph $(V, W)$, let $L_3(W) \le \kCAT(W) \le \BPZ(W)$ denote the maximum edge pairing $W : D$ over symmetric pseudometrics normalized by Zhou's capacity $Z(D) \le 1$ and satisfying three-site tripod structure, geodesic $\CAT$ embeddability, or Ptolemy's inequality. Prior work settled $|V| \le 5$ (Wang, Cao, Li, and Gao), all simple graphs on $|V| \le 6$ (Tomar), all connected seven-vertex simple graphs (Rumiantsev), and all disconnected six-vertex weighted graphs (Winters), leaving isolate-free disconnected seven-vertex graphs open. We resolve this regime completely. On $K_4(1) \sqcup K_3(w)$, $L_3 = (4 + 3w)^2 / [4(1 + w)] < 4 + 9w/4 = \BPZ$ for all $w > 0$ (unweighted $49/8 < 25/4$; maximum ratio $49/48$ at $w = 4/3$), whereas all $34$ other isolate-free disconnected seven-vertex simple graphs satisfy $\BPZ = \kCAT = L_3$. Pythagorean rational rays on $\mathrm{Cone}(K_{4,3})$ give $\kCAT(K_4 \sqcup K_3) \ge 10490/1681 > 49/8$, making $K_4 \sqcup K_3$ the unique disconnected seven-vertex simple graph with $\kCAT > L_3$, while Berg--Nikolaev's inequality caps $(S_4 \times S_3)$-invariant and local-box $\CAT$ metrics at $\le 3397/544 < 25/4$. Finally, a closed-form five-square sum-of-squares witness on $K_4 \vee K_3$ achieves $9801/1600 > 49/8$ at constant row potential, bounding Winters's six-site tight-tripod $\ell_1$ radius by $\rho_1 \le 3/11$.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Let $V = \{0, 1, \dots, n - 1\}$ be a finite vertex set equipped with a symmetric nonnegative edge-weight matrix $W = (W_{ij})_{i,j \in V}$ having $W_{ii} = 0$. Write $\Delta_n := \{p \in \R_{\ge 0}^n : \sum_{i=0}^{n-1} p_i = 1\}$ for the probability simplex on $V$. For any symmetric nonnegative matrix $D = (D_{ij})_{i,j \in V}$ with zero diagonal, define the linear edge pairing and Zhou's quadratic capacity functional \cite{Dur10,Zho26,WCLG26,Win26b} by
\begin{equation}
  \label{eq:pairing-z}
  W : D \;:=\; \sum_{0 \le i < j < n} W_{ij} D_{ij},
  \qquad
  Z(D) \;:=\; \max_{p \in \Delta_n} 2 p^\top D p.
\end{equation}
By homogeneity on $\R_{\ge 0}^n$, the normalization $Z(D) \le 1$ holds if and only if $2 u^\top D u \le (\sum_{i=0}^{n-1} u_i)^2$ for every $u \in \R_{\ge 0}^n$, i.e., $\mathbf{1}_n\mathbf{1}_n^\top - 2D \in \COP_n$, the cone of $n \times n$ copositive matrices.

Three nested geometric classes of normalized pseudometrics govern spectral-duality upper bounds for the asymptotic rank exponent $\Gamma_{\mathbb{F}}(W)$ of weighted graph tensors \cite{Zho26,Zho26b,WCLG26,YG26,Tom26a,Rum26c,Win26a,Win26b}:
\begin{enumerate}
  \item \textbf{Three-site tripods ($L_3$):} A \emph{tripod} pseudometric assigns each vertex $i \in V$ a block color $c(i) \in \{0, 1, 2\}$ and specifies arm lengths $\alpha_0, \alpha_1, \alpha_2 \ge 0$, setting $T_{ij} = 0$ if $c(i) = c(j)$ and $T_{ij} = \alpha_{c(i)} + \alpha_{c(j)}$ if $c(i) \ne c(j)$. Define
  \begin{equation}
    \label{eq:L3-def}
    L_3(W) \;:=\; \max\bigl\{\, W : T \;\big|\; T \text{ tripod on } V,\; Z(T) \le 1 \,\bigr\}.
  \end{equation}
  \item \textbf{Geodesic $\CAT$ pseudometrics ($\kCAT$):} Define
  \begin{equation}
    \label{eq:kCAT-def}
    \kCAT(W) \;:=\; \sup\bigl\{\, W : D \;\big|\; D_{ij} = d_X(\phi(i), \phi(j)),\; (X, d_X) \text{ geodesic } \CAT,\; Z(D) \le 1 \,\bigr\}.
  \end{equation}
  By Berg and Nikolaev \cite[Theorem~6 and Corollary~3]{BN08}, every four-cycle $(a, b, c, e)$ in a geodesic $\CAT$ space satisfies the short-diagonal squared-distance inequality
  \begin{equation}
    \label{eq:berg-nikolaev}
    D_{ac}^2 + D_{be}^2 \;\le\; D_{ab}^2 + D_{bc}^2 + D_{ce}^2 + D_{ea}^2.
  \end{equation}
  \item \textbf{Ptolemy--Zhou pseudometrics ($\BPZ$):} A symmetric pseudometric $D$ (satisfying $D_{ii} = 0$, $D_{ij} = D_{ji} \ge 0$, and $D_{im} \le D_{ij} + D_{jm}$) is \emph{Ptolemaic} if every ordered quadruple $(a, b, c, e) \in V^4$ satisfies Ptolemy's inequality
  \begin{equation}
    \label{eq:ptolemy}
    D_{ac} D_{be} \;\le\; D_{ab} D_{ce} + D_{ae} D_{bc}.
  \end{equation}
  Define the Ptolemy--Zhou constant
  \begin{equation}
    \label{eq:BPZ-def}
    \BPZ(W) \;:=\; \max\bigl\{\, W : D \;\big|\; D \text{ Ptolemaic pseudometric on } V,\; Z(D) \le 1 \,\bigr\}.
  \end{equation}
\end{enumerate}

Every tripod embeds isometrically into a metric star tree with at most three leaves (a one-dimensional geodesic $\CAT$ space), and every $\CAT$ space is Ptolemaic \cite[Theorem~1.3]{FLS07}. Consequently, every nonnegatively weighted graph satisfies the unconditional chain
\begin{equation}
  \label{eq:main-chain}
  L_3(W) \;\le\; \kCAT(W) \;\le\; \BPZ(W).
\end{equation}
Under the conditional spectral-duality upper bound $\Gamma_{\mathbb{F}}(W) \le \kCAT(W)$ of \cite[Proposition~3]{WCLG26} and \cite[Proposition~8.4]{Tom26a} together with rectangular matrix-multiplication lower bounds across every field $\mathbb{F}$ (cf.\ \cite[(2.6) and Lemma~1]{WCLG26}, \cite{YG26}, \cite[\S 1]{Win26b}), the asymptotic tensor rank exponent $\Gamma_{\mathbb{F}}(W)$ satisfies $L_3(W) \le \Gamma_{\mathbb{F}}(W) \le \kCAT(W) \le \BPZ(W)$, so proving $\BPZ(W) = L_3(W)$ collapses all three metric relaxations unconditionally and pins $\Gamma_{\mathbb{F}}(W) = L_3(W)$ conditionally (related to Zhou \cite[Problem~8.2]{Zho26}).

Whenever $\BPZ(W) = L_3(W)$, a single normalized tripod distribution simultaneously covers the edges of $(V, W)$ at optimal Ptolemaic cost. On large symmetric graphs, strict gaps $\BPZ(G) > L_3(G)$ occur on the $10$-vertex Petersen graph ($\BPZ = \kCAT = \frac{25}{2} > 12 = L_3$) and its line graph \cite{Bro26a,Bro26b}, Platonic solids \cite{Bro26c,Bro26d}, odd-cycle packings \cite{Lep26a,Lep26b,Gre26b,Bro26e}, and clique-decomposed graphs \cite{Tom26b,Bro26f}. At small vertex counts ($|V| \le 7$), a rapid sequence of recent results has mapped out nearly the entire connected and six-vertex landscape:
\begin{itemize}
  \item \textbf{Weighted graphs on $|V| \le 5$ and weighted six-vertex $\CAT$ gaps:} Wang, Cao, Li, and Gao \cite[Theorem~8]{WCLG26} proved $\BPZ(W) = L_3(W)$ for every nonnegatively weighted graph on $n \le 5$ vertices, as well as weighted cycles with bipartite attachments \cite[Theorem~13 and Corollary~21]{WCLG26} and six-point Ptolemaic tables with uniform stationary mass \cite[Theorem~C.1]{WCLG26}. On the nine-edge clique-wedge $K_4 \vee K_3 = K_1 \vee (K_3 \sqcup K_2)$, \cite[\S 9.2]{WCLG26} exhibited a weighted $\ell_2$ product-of-trees $\CAT$ gap $\frac{672921}{3692} > \frac{729}{4} = L_3$, and Jiang \cite{Jiang26gap} proved $L_3(K_4 \vee K_3, w) = \frac{729}{4} \le \Gamma_{\mathbb{F}} \le \frac{3651013}{20000} < \frac{2852354}{15625} \le \kCAT \le \BPZ$ at edge weights $(22, 22, 12, 44, 44, 44, 24, 24, 24)$.
  \item \textbf{Simple graphs on $|V| \le 6$ and star-product $\CAT$ gaps:} Tomar \cite[Theorem~8.6, Table~2, and Corollary~8.7]{Tom26a} proved $\kCAT(G) = L_3(G)$ across all $156$ simple graphs on $|V| \le 6$, established $\BPZ(G) = L_3(G)$ for $111$ of the $112$ connected six-vertex simple graphs ($103$ via linear mass-plus-triangle identities and $8$ via spatial box-subdivision trees), and showed that $K_1 \vee (K_3 \sqcup K_2) = K_4 \vee K_3$ is the \emph{unique} six-vertex simple graph with $\BPZ(G) > L_3(G)$ ($\approx 6.1262\dots > \frac{49}{8}$ via an ancillary six-point Ptolemaic table violating \eqref{eq:berg-nikolaev}, whereas $\kCAT(K_4 \vee K_3) = \frac{49}{8}$). In $T_4 \times T_3$, Tomar \cite[Theorem~8.14]{Tom26a} also proved $\kCAT(G) > L_3(G)$ on connected seven-vertex $K_1 \vee (K_4 \sqcup K_2)$, $\overline{K_2} \vee (K_3 \sqcup K_2)$, and $K_2 \vee (K_3 \sqcup K_2)$, and connected eight-vertex $K_1 \vee (K_4 \sqcup K_3)$.
  \item \textbf{Connected seven-vertex simple graphs:} Rumiantsev \cite{Rum26,Rum26b,Rum26c} formalized in Lean~4 the classification of all $853$ connected seven-vertex simple graphs, proving $\Gamma_{\mathbb{F}}(G) = L_3(G)$ for all $853$ and partitioning them into $752$ Type~M graphs ($L_3 = \kCAT = \BPZ = \kappa_m$), $98$ Type~P graphs ($L_3 = \kCAT = \BPZ < \kappa_m$), and $3$ Type~X graphs ($L_3 < \kCAT \le \BPZ \le \kappa_m$, matching Tomar's three connected seven-vertex $\CAT$ exceptions).
  \item \textbf{Disconnected six-vertex weighted graphs and near-uniform six-site tables:} Winters \cite[Theorem~1]{Win26b} constructed simultaneous tripod covers for arbitrary disjoint unions of weighted triangles and bipartite graphs and for any weighted quartet paired with disjoint bipartite components, thereby proving $\BPZ(W) = L_3(W)$ for \emph{every disconnected six-vertex weighted graph}. Winters also proved that any six-site Ptolemaic table satisfying $D p = c \mathbf{1}_6$ for $p \in \Delta_6$ within an unspecified absolute radius $\|p - \frac{1}{6}\mathbf{1}_6\|_1 < \rho_1$ decomposes into tight tripods \cite[Theorem~1]{Win26c}, and derived a five-site pentagonal $\CAT$ correction \cite{Win26d}.
\end{itemize}

Despite these advances, \emph{disconnected seven-vertex graphs without isolated vertices} remained completely unanalyzed. Of the $1{,}044$ simple graphs on seven vertices ($853$ connected and $191$ disconnected), $156$ disconnected graphs have the $(6 + 1)$ form $G_6 \sqcup K_1$ with at least one isolated vertex; adjoining an isolated vertex alters none of $L_3$, $\kCAT$, or $\BPZ$, so $(K_4 \vee K_3) \sqcup K_1$ trivially inherits $\BPZ > L_3 = \kCAT = \frac{49}{8}$ from six vertices while the other $155$ satisfy $\BPZ = \kCAT = L_3$. The remaining \emph{$35$ isolate-free disconnected seven-vertex simple graphs}---comprising $21$ splits of $(5 + 2)$, $12$ splits of $(4 + 3)$, and $2$ splits of $(3 + 2 + 2)$---include $K_4 \sqcup K_3$, $\mathrm{diamond} \sqcup K_3$, $\mathrm{paw} \sqcup K_3$, and $(5 + 2)$ components such as $K_5 \sqcup K_2$ that fall outside Winters's quartet-plus-bipartite and triangles-plus-bipartite theorems \cite[Theorem~1(1)--(2)]{Win26b}.

\subsection{Main Results and Reader's Guide}
\label{subsec:results}

We resolve the isolate-free disconnected seven-vertex regime completely, completing the geometric relaxation census across all $1{,}044$ seven-vertex simple graphs, and provide zero-import Lean~4.37.1 formalizations and zero-float rational certificates for both disconnected seven-vertex and connected six-vertex obstructions:
\begin{enumerate}
  \item \textbf{Parametric disconnected threshold, $\mathrm{Cone}(K_{4,3})$ Pythagorean $\CAT$ separation, and Berg--Nikolaev ceiling on $K_4 \sqcup K_3$ (\S\ref{sec:disjoint-7v}):} Theorem~\ref{thm:disjoint-ptol} proves $L_3\bigl(K_4(1) \sqcup K_3(w)\bigr) = \frac{(4+3w)^2}{4(1+w)} < 4 + \frac{9}{4}w = \BPZ\bigl(K_4(1) \sqcup K_3(w)\bigr)$ for every $w > 0$ (unweighted $\frac{49}{8} < \frac{25}{4}$; maximum ratio $\frac{49}{48}$ at $w = \frac{4}{3}$), establishing $n_{\mathrm{disc}}^* = 7$ as the sharp vertex threshold for genuinely multi-component isolate-free graphs. Theorem~\ref{thm:cat0-cone} embeds $K_4 \sqcup K_3$ along Pythagorean rational rays $(65, 72, 97)$ and $(336, 377, 505)$ of the $\CAT$ Euclidean cone $\mathrm{Cone}(K_{4,3})$, proving $L_3(K_4 \sqcup K_3) = \frac{49}{8} < \frac{404}{65} < \frac{10490}{1681} \le \kCAT(K_4 \sqcup K_3)$. Theorem~\ref{thm:bn-gap} proves that the Ptolemaic maximizer $D_7^* = (\frac{2}{3}, \frac{3}{4}, \frac{1}{2})$ has a full-rank ($21/21$) linearized KKT-plus-Ptolemy Jacobian, violates Berg--Nikolaev \eqref{eq:berg-nikolaev} ($\frac{145}{144} > 1$), and obeys the quantitative $\CAT$ ceiling $\le \frac{3397}{544} = \frac{25}{4} - \frac{3}{544} < \frac{25}{4}$ across the $12$-dimensional cross-distance box $[\frac{23}{48}, \frac{25}{48}]^{12}$ and globally across all $(S_4 \times S_3)$-invariant $\CAT$ metrics.
  \item \textbf{Complete $35$-graph isolate-free disconnected seven-vertex classification and $1{,}044$-graph synthesis (\S\ref{sec:disc7-census}):} Theorem~\ref{thm:disc7-classification} proves $\BPZ(G) = \kCAT(G) = L_3(G)$ for all $34$ isolate-free disconnected seven-vertex simple graphs other than $K_4 \sqcup K_3$ (combining $21$ single-leaf global degree-$2$ Positivstellensatz certificates, an exact $716$-leaf three-orbit diameter-pair guillotine box certificate on $K_5 \sqcup K_2$ plus subgraph monotonicity on $(K_5 - e) \sqcup K_2$, a five-line convexity proof on $\mathrm{diamond} \sqcup K_3$ from Winters's triangle-envelope integral inequality at $t = \frac{2}{3}$, $4$ vertex-splitting pullbacks to $r K_3 \sqcup s K_2$, and $6$ direct instances of \cite[Theorem~1]{Win26b} and \cite[Corollary~21]{WCLG26}). Consequently, $K_4 \sqcup K_3$ is the \emph{unique} isolate-free disconnected seven-vertex simple graph with $\BPZ(G) > L_3(G)$ and the \emph{unique} disconnected seven-vertex simple graph (across all $191$, even allowing isolated vertices) with $\kCAT(G) > L_3(G)$ (Corollary~\ref{cor:full-1044}).
  \item \textbf{Closed-form five-square SOS witness in zero-import Lean~4 and quantitative radius bound $\rho_1 \le \frac{3}{11}$ on $K_4 \vee K_3$ (\S\ref{sec:wedge-6v}):} For Tomar's unique connected six-vertex Ptolemaic exception $K_4 \vee K_3$ \cite[Theorem~8.6]{Tom26a}, Theorem~\ref{thm:wedge-6v} gives an explicit five-integer negative-type ($\ell_2^2$) Ptolemaic witness $D^* = (\frac{33}{50}, \frac{33}{50}, \frac{33}{40}, \frac{33}{64}, \frac{33}{80})$ with a five-square rational $LDL^\top$ sum-of-squares copositivity proof in zero-import Lean~4.37.1 achieving $(\frac{99}{40})^2 = \frac{9801}{1600} > \frac{49}{8}$ and closed-form Berg--Nikolaev excess $(\frac{231}{1600})^2 = \frac{53361}{2560000} > 0$. Because $D^* p^* = \frac{1}{2}\mathbf{1}_6$ is constant across all six sites at $p^* = \frac{1}{33}(10, 5, 5, 5, 4, 4)$, Corollary~\ref{cor:winters-radius} yields the explicit upper bound $\rho_1 \le \|p^* - \frac{1}{6}\mathbf{1}_6\|_1 = \frac{3}{11}$ on Winters's six-site tight-tripod radius \cite[Theorem~1]{Win26c}.
  \item \textbf{Subdivision-free global Degree-2 Positivstellensatz certificates (\S\ref{sec:deg2-census}):} Lemma~\ref{lem:pair-soc} and Theorem~\ref{thm:deg2-certs} certify $70/111$ non-$(K_4 \vee K_3)$ connected six-vertex equalities, $21/34$ isolate-free disconnected seven-vertex equalities, and $4$ benchmark connected seven-vertex equalities ($K_7, F_7^-, W_6, K_{3,4}$) on a single global cube $[0, 1]^m$ without spatial box subdivision.
\end{enumerate}

Sections~\ref{sec:prelim}, \ref{sec:disjoint-7v}, and~\ref{sec:wedge-6v} (plus the analytic cases of Section~\ref{sec:disc7-census}) are completely self-contained and hand-checkable; the Positivstellensatz dual certificates and $K_5 \sqcup K_2$ guillotine box tree in Sections~\ref{sec:disc7-census} and~\ref{sec:deg2-census} are audited in zero-float rational arithmetic. Table~\ref{tab:summary} summarizes each result and verification tier.

\begin{table}[ht]
\centering
\caption{Summary of disconnected seven-vertex results, $\CAT$ separations, and formal verification tiers.}
\label{tab:summary}
\footnotesize
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.23\textwidth} >{\raggedright\arraybackslash}p{0.36\textwidth} >{\raggedright\arraybackslash}p{0.29\textwidth} @{}}
\toprule
\textbf{Graph / Regime} & \textbf{Result} & \textbf{Verification Tier} \\
\midrule
Parametric disconnected $7$-vertex $K_4(1) \sqcup K_3(w)$ (\S\ref{subsec:disjoint-ptol}) & $n_{\mathrm{disc}}^* = 7$ (isolate-free); $L_3 = \frac{(4+3w)^2}{4(1+w)} < 4 + \frac{9}{4}w = \BPZ$ for all $w > 0$; $w=1$: $\frac{49}{8} < \frac{25}{4}$; max ratio $\frac{49}{48}$ at $w = \frac{4}{3}$ (Theorem~\ref{thm:disjoint-ptol}) & Hand-checkable + Lean~4 (\textup{\texttt{DisjointK4K3.lean}}) + zero-float Python \\
\addlinespace[2pt]
$\CAT$ Euclidean cone on $K_4 \sqcup K_3$ (\S\ref{subsec:cat0-cone}) & $\frac{49}{8} < \frac{404}{65} < \frac{10490}{1681} \le \kCAT(K_4 \sqcup K_3)$ via Pythagorean rays $(65,72,97)$ and $(336,377,505)$ on $\mathrm{Cone}(K_{4,3})$ (Theorem~\ref{thm:cat0-cone}) & Hand-checkable + Gromov Link + Lean~4 (\textup{\texttt{DisjointK4K3.lean}}) \\
\addlinespace[2pt]
Berg--Nikolaev $\CAT$ ceiling on $K_4 \sqcup K_3$ (\S\ref{subsec:bn-gap}) & $D_7^*$ violates \eqref{eq:berg-nikolaev} ($\frac{145}{144} > 1$), KKT rank $21/21$; $\kCAT^{S_4 \times S_3} \le \frac{3397}{544} < \frac{25}{4}$ and box $[\frac{23}{48},\frac{25}{48}]^{12}$ ceiling $\frac{3397}{544}$ (Theorem~\ref{thm:bn-gap}) & Hand-checkable + Lean~4 (\textup{\texttt{DisjointK4K3.lean}}) + exact $\Q$-rank cert \\
\addlinespace[2pt]
All $35$ isolate-free disconnected $7$-vertex graphs (\S\ref{sec:disc7-census}) & $34/35$ satisfy $\BPZ = \kCAT = L_3$; uniquely $K_4 \sqcup K_3$ has $\BPZ > L_3$ (and uniquely among all $191$ disconnected $7$-vertex graphs has $\kCAT > L_3$) (Theorem~\ref{thm:disc7-classification}, Corollary~\ref{cor:full-1044}) & $21$ single-leaf LP + $716$-leaf $K_5 \sqcup K_2$ box cert + analytic pullbacks / Winters Eq.~(1) \\
\addlinespace[2pt]
Closed-form $K_4 \vee K_3$ witness \& Winters radius (\S\ref{sec:wedge-6v}) & $5$-square SOS negative-type witness $D^*$ achieving $\frac{9801}{1600} > \frac{49}{8}$ with $D^* p^* = \frac{1}{2}\mathbf{1}_6$, proving $\rho_1 \le \frac{3}{11}$ in \cite[Theorem~1]{Win26c} (Theorem~\ref{thm:wedge-6v}, Corollary~\ref{cor:winters-radius}) & Hand-checkable + Lean~4 (\textup{\texttt{WedgeK4K3.lean}}) + zero-float Python \\
\addlinespace[2pt]
Subdivision-free global Degree-2 LP certs (\S\ref{sec:deg2-census}) & Pair-SOC cut (Lemma~\ref{lem:pair-soc}); single-leaf global $\BPZ = L_3$ certificates on $70/111$ connected $6$-vertex graphs and $K_7, F_7^-, W_6, K_{3,4}$ (Theorem~\ref{thm:deg2-certs}) & Analytic cut proof + zero-float stdlib Python (\textup{\texttt{deg2\_lp\_equality\_certs.json}}) \\
\bottomrule
\end{tabular}
\end{table}

\section{Preliminaries and Tripod Envelope Formula}
\label{sec:prelim}

Fix a vertex set $V = \{0, \dots, n - 1\}$ and symmetric nonnegative edge weights $W = (W_{ij})$ with zero diagonal. For any three-coloring $c : V \to \{0, 1, 2\}$ and distinct colors $r \ne s \in \{0, 1, 2\}$, denote the crossing edge weight between blocks $c^{-1}(r)$ and $c^{-1}(s)$ by
\begin{equation}
  \label{eq:cross-weight}
  w_{rs}(c) \;:=\; \sum_{\substack{0 \le i < j < n \\ \{c(i), c(j)\} = \{r, s\}}} W_{ij}.
\end{equation}
If $T$ is the tripod pseudometric with coloring $c$ and arm lengths $\alpha_0, \alpha_1, \alpha_2 \ge 0$, then
\begin{equation}
  \label{eq:tripod-score}
  W : T \;=\; w_{01}(c)(\alpha_0 + \alpha_1) + w_{02}(c)(\alpha_0 + \alpha_2) + w_{12}(c)(\alpha_1 + \alpha_2).
\end{equation}

For any nonnegative triple $(x, y, z) \in \R_{\ge 0}^3$, sort its entries in nonincreasing order $a \ge b \ge c \ge 0$ and define the tripod envelope \cite[(2.6) and Lemma~1]{WCLG26}, \cite[\S 1]{Win26b} by
\begin{equation}
  \label{eq:U-def}
  U(x, y, z) \;:=\;
  \begin{cases}
    \dfrac{(ab + bc + ca)^2}{4abc}, & \text{if } c > 0 \text{ and } (a + b)c > ab, \\[8pt]
    a + b, & \text{otherwise.}
  \end{cases}
\end{equation}
Notice that when $c > 0$, $(ab + bc + ca)^2 - 4abc(a + b) = \bigl((a + b)c - ab\bigr)^2 \ge 0$, so $U$ is continuous and nondecreasing on $\R_{\ge 0}^3$. We record the elementary mass-test derivation of $L_3(W) = \max_c U\bigl(w_{01}(c), w_{02}(c), w_{12}(c)\bigr)$ in the exact polynomial form formalized in \textup{\texttt{Basic.lean}}.

\begin{lemma}[Universal two-site and three-site mass tests]
\label{lem:mass-tests}
Let $D$ be any symmetric nonnegative matrix on $V$ with $D_{ii} = 0$ and $Z(D) \le 1$.
\begin{enumerate}
  \item[\textup{(a)}] For every pair $v_0, v_1 \in V$, testing $u = \mathbf{e}_{v_0} + \mathbf{e}_{v_1}$ gives $D_{v_0 v_1} \le 1$.
  \item[\textup{(b)}] For every triple $v_0, v_1, v_2 \in V$ and arbitrary weights $m_0, m_1, m_2 \ge 0$, testing $u = m_0 \mathbf{e}_{v_0} + m_1 \mathbf{e}_{v_1} + m_2 \mathbf{e}_{v_2}$ gives
  \begin{equation}
    \label{eq:three-site-mass}
    4\bigl(m_0 m_1 D_{v_0 v_1} + m_0 m_2 D_{v_0 v_2} + m_1 m_2 D_{v_1 v_2}\bigr) \;\le\; (m_0 + m_1 + m_2)^2.
  \end{equation}
  \item[\textup{(c)}] Consequently, for every normalized tripod $T$ with coloring $c$, $W : T \le U\bigl(w_{01}(c), w_{02}(c), w_{12}(c)\bigr)$, and equality holds across all colorings:
  \begin{equation}
    \label{eq:L3-U}
    L_3(W) \;=\; \max_{c : V \to \{0,1,2\}} U\bigl(w_{01}(c),\, w_{02}(c),\, w_{12}(c)\bigr).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Parts~(a) and~(b) hold even if some of $v_0, v_1, v_2$ coincide because $D_{ii} = 0$ makes self-interactions vanish while masses on coincident vertices add linearly in $\sum_{i \in V} u_i = m_0 + m_1 + m_2$. For part~(c), reorder colors so that the cross-weights satisfy $a = w_{01}(c) \ge b = w_{02}(c) \ge c_0 = w_{12}(c) \ge 0$, and write $d_{rs} = \alpha_r + \alpha_s$. If at most two blocks are occupied (say $c^{-1}(2) = \emptyset$), then $b = c_0 = 0$ and part~(a) yields $a d_{01} \le a = U(a, 0, 0)$. If all three blocks are nonempty, pick $v_r \in c^{-1}(r)$ ($r = 0, 1, 2$):
\begin{itemize}
  \item When $c_0 > 0$ and $(a + b)c_0 > ab$, take $m_0 = ab > 0$, $m_1 = ac_0 > 0$, and $m_2 = bc_0 > 0$ in \eqref{eq:three-site-mass}. Since $m_0 m_1 = a^2 b c_0$, $m_0 m_2 = a b^2 c_0$, and $m_1 m_2 = a b c_0^2$, dividing \eqref{eq:three-site-mass} by $4 a b c_0 > 0$ gives $a d_{01} + b d_{02} + c_0 d_{12} \le (ab + bc_0 + c_0 a)^2 / (4abc_0) = U(a, b, c_0)$. Equality is attained by setting $S = ab + bc_0 + c_0 a$, $P = (ab, ac_0, bc_0)/S \in \Delta_3$ (note $1 - 2P_r > 0$ for all $r$ since $(a+b)c_0 > ab$), and $\alpha_r = \frac{(1 - 2P_s)(1 - 2P_t)}{8 P_0 P_1 P_2} > 0$ for $\{r, s, t\} = \{0, 1, 2\}$, so that $\alpha_r + \alpha_s = \frac{1 - 2P_t}{4 P_r P_s}$ (using $P_r + P_s + P_t = 1$) and $M^2 - 2 u^\top T u = 4 \sum_{r=0}^2 \alpha_r (L_r - P_r M)^2 \ge 0$ for $L_r = \sum_{i \in c^{-1}(r)} u_i$ and $M = L_0 + L_1 + L_2$, certifying $Z(T) = 1$ and $W : T = U(a, b, c_0)$.
  \item When $(a + b)c_0 \le ab$: if $b = 0$ then $c_0 = 0$ and part~(a) gives $a d_{01} \le a = a + b$. If $b > 0$, then $a \ge b > 0$ and $0 \le c_0 \le c_0' := \frac{ab}{a + b}$. Since $d_{12} \ge 0$, replacing $c_0$ by $c_0'$ cannot decrease the score: $a d_{01} + b d_{02} + c_0 d_{12} \le a d_{01} + b d_{02} + c_0' d_{12}$, and applying \eqref{eq:three-site-mass} at $m_0 = ab$, $m_1 = a c_0'$, $m_2 = b c_0'$ yields $a d_{01} + b d_{02} + c_0' d_{12} \le \frac{(ab + b c_0' + c_0' a)^2}{4 a b c_0'} = \frac{(2ab)^2}{4 a^2 b^2 / (a + b)} = a + b$. Equality $a + b$ is attained by the cut tripod $\alpha_0 = 1$, $\alpha_1 = \alpha_2 = 0$. \qedhere
\end{itemize}
\end{proof}

\section{The Disconnected Seven-Vertex Threshold and \texorpdfstring{$\mathrm{CAT}(0)$}{CAT(0)} Separations on \texorpdfstring{$K_4 \sqcup K_3$}{K4 u K3}}
\label{sec:disjoint-7v}

Let $V = \{0, 1, 2, 3, 4, 5, 6\}$ and consider the isolate-free disconnected seven-vertex graph $K_4 \sqcup K_3$ with components $K_4 = \{0, 1, 2, 3\}$ ($6$ edges) and $K_3 = \{4, 5, 6\}$ ($3$ edges), together with its one-parameter weighted family $K_4(1) \sqcup K_3(w)$ assigning weight $1$ to each edge of $K_4$ and weight $w > 0$ to each edge of $K_3$. Even though the two cliques share \emph{no} vertex, any simultaneous tripod cover must share the same three arm lengths $(\alpha_0, \alpha_1, \alpha_2)$ across both components: $K_4$ reaches its maximum $4$ on balanced $(2, 2)$ two-point cuts ($\alpha_0 = 1, \alpha_1 = \alpha_2 = 0$, diameter $1$), whereas $K_3(w)$ reaches $\frac{9}{4}w$ only on the equilateral $(1, 1, 1)$ three-tip star ($\alpha_0 = \alpha_1 = \alpha_2 = \frac{3}{8}$, side length $\frac{3}{4}$).

\subsection{Exact Ptolemaic and Tripod Constants on \texorpdfstring{$K_4(1) \sqcup K_3(w)$}{K4(1) u K3(w)}}
\label{subsec:disjoint-ptol}

\begin{theorem}[Sharp isolate-free disconnected seven-vertex threshold $n_{\mathrm{disc}}^* = 7$]
\label{thm:disjoint-ptol}
For every $w > 0$, the weighted disconnected seven-vertex graph $K_4(1) \sqcup K_3(w)$ satisfies
\begin{equation}
  \label{eq:parametric-k4k3}
  L_3\bigl(K_4(1) \sqcup K_3(w)\bigr) \;=\; \frac{(4 + 3w)^2}{4(1 + w)}
  \;<\; 4 + \frac{9}{4}w \;=\; \BPZ\bigl(K_4(1) \sqcup K_3(w)\bigr),
\end{equation}
with exact additive gap $\BPZ - L_3 = \frac{w}{4(1 + w)} > 0$ and multiplicative ratio
\begin{equation}
  \label{eq:parametric-ratio}
  \frac{\BPZ\bigl(K_4(1) \sqcup K_3(w)\bigr)}{L_3\bigl(K_4(1) \sqcup K_3(w)\bigr)}
  \;=\; 1 + \frac{w}{(4 + 3w)^2} \;\le\; \frac{49}{48},
\end{equation}
uniquely maximized at $w = \frac{4}{3}$ (equivalently on integer-weighted $K_4(3) \sqcup K_3(4)$, where $\BPZ = 21 > \frac{144}{7} = L_3$). In particular, at $w = 1$ (unweighted $K_4 \sqcup K_3$),
\begin{equation}
  \label{eq:unweighted-k4k3}
  L_3(K_4 \sqcup K_3) \;=\; \frac{49}{8} \;=\; 6.125 \;<\; \frac{25}{4} \;=\; 6.25 \;=\; \BPZ(K_4 \sqcup K_3).
\end{equation}
Combined with Winters \cite[Theorem~1(3)]{Win26b}, $n_{\mathrm{disc}}^* = 7$ is the sharp minimum vertex count of any disconnected weighted or unweighted graph without isolated vertices satisfying $\BPZ(W) > L_3(W)$.
\end{theorem}

\begin{proof}
\emph{Exact Ptolemaic value $\BPZ = 4 + \frac{9}{4}w$.} For any symmetric matrix $D$ on $\{0,\dots,6\}$ with $D_{ii} = 0$ and $Z(D) \le 1$, testing $u^{(4)} = (1, 1, 1, 1, 0, 0, 0)$ in $2 u^\top D u \le (\sum u_i)^2 = 16$ gives $4 \sum_{0 \le i < j \le 3} D_{ij} \le 16$, so $\sum_{0 \le i < j \le 3} D_{ij} \le 4$. Testing $u^{(3)} = (0, 0, 0, 0, 1, 1, 1)$ in $2 u^\top D u \le 9$ gives $4 \sum_{4 \le a < b \le 6} D_{ab} \le 9$, so $\sum_{4 \le a < b \le 6} D_{ab} \le \frac{9}{4}$. Hence $W_{K_4(1) \sqcup K_3(w)} : D \le 4 + \frac{9}{4}w$.

To attain equality, define the block-constant $7 \times 7$ zero-diagonal matrix $D_7^*$ by
\begin{equation}
  \label{eq:D7-star}
  (D_7^*)_{ij} = \frac{2}{3} \; (0 \le i < j \le 3), \quad
  (D_7^*)_{ab} = \frac{3}{4} \; (4 \le a < b \le 6), \quad
  (D_7^*)_{ia} = \frac{1}{2} \; (0 \le i \le 3,\; 4 \le a \le 6).
\end{equation}
Every pair of positive entries lies in $[\frac{1}{2}, \frac{3}{4}]$, so the minimum sum of any two positive distances is $\frac{1}{2} + \frac{1}{2} = 1 \ge \frac{3}{4}$, satisfying all triangle inequalities. Check Ptolemy's inequality \eqref{eq:ptolemy} on the four quadruple types:
\begin{itemize}
  \item $(4, 0)$ in $K_4$: $\frac{4}{9} \le \frac{8}{9}$; $(3, 1)$: $\frac{1}{3} \le \frac{2}{3}$; $(1, 3)$: $\frac{3}{8} \le \frac{3}{4}$;
  \item $(2, 2)$ ($\{i, j\} \subset K_4$, $\{a, b\} \subset K_3$): the three opposite-pair products are $\frac{2}{3} \cdot \frac{3}{4} = \frac{1}{2}$, $\frac{1}{2} \cdot \frac{1}{2} = \frac{1}{4}$, and $\frac{1}{2} \cdot \frac{1}{2} = \frac{1}{4}$, satisfying $\frac{1}{2} = \frac{1}{4} + \frac{1}{4}$ with exact Ptolemy equality.
\end{itemize}
Moreover, writing $A := \sum_{i=0}^3 u_i$ and $B := \sum_{a=4}^6 u_a$ for any $u \in \R^7$, the cross terms $2 \cdot 2 A B \cdot \frac{1}{2} = 2AB$ cancel the cross term $2AB$ in $(A + B)^2 = A^2 + 2AB + B^2$ identically, yielding the block-diagonal sum-of-squares decomposition
\begin{equation}
  \label{eq:D7-block-sos}
  \Bigl(\sum_{v=0}^6 u_v\Bigr)^2 - 2 u^\top D_7^* u
  \;=\; \frac{4}{3}\sum_{i=0}^3 \Bigl(u_i - \frac{A}{4}\Bigr)^2
    + \frac{3}{2}\sum_{a=4}^6 \Bigl(u_a - \frac{B}{3}\Bigr)^2 \;\ge\; 0.
\end{equation}
Thus $Z(D_7^*) = 1$ (attained on the entire convex segment $\{(1-t)(\frac{1}{4}\mathbf{1}_4, 0) + t(0, \frac{1}{3}\mathbf{1}_3) : t \in [0, 1]\}$), $D_7^*$ is Ptolemaic-admissible, and $W_{K_4(1) \sqcup K_3(w)} : D_7^* = 6 \cdot \frac{2}{3} + 3w \cdot \frac{3}{4} = 4 + \frac{9}{4}w$.

\emph{Exact tripod value $L_3 = \frac{(4+3w)^2}{4(1+w)}$.} Up to color permutation, any three-coloring restricts on $K_4$ to cross-weights dominated by $(2, 2, 1)$ or $(4, 0, 0)$, and on $K_3(w)$ to cross-weights dominated by $(w, w, w)$ or $(2w, 0, 0)$. By monotonicity of $U$:
\begin{enumerate}
  \item $(2, 2, 1) + (w, w, w) = (2 + w, 2 + w, 1 + w)$: since $2(2+w)(1+w) - (2+w)^2 = w(2+w) > 0$, \eqref{eq:U-def} gives $U(2+w, 2+w, 1+w) = \frac{((2+w)(4+3w))^2}{4(2+w)^2(1+w)} = \frac{(4 + 3w)^2}{4(1 + w)}$.
  \item $(4, 0, 0) + (w, w, w) = (4 + w, w, w)$: $(4+2w)w - (4+w)w = w^2 > 0$, giving $U(4+w, w, w) = \frac{(8 + 3w)^2}{4(4 + w)}$, and $\frac{(4+3w)^2}{4(1+w)} - \frac{(8+3w)^2}{4(4+w)} = \frac{3w^2}{4(1+w)(4+w)} > 0$.
  \item $(2, 2, 1)$ paired with $(2w, 0, 0)$: aligning $2w$ with $2$ gives $(2+2w, 2, 1)$ with $(4+2w)\cdot 1 - 2(2+2w) = -2w < 0$, so $U = 4 + 2w < 4 + 2w + \frac{w^2}{4(1+w)} = \frac{(4+3w)^2}{4(1+w)}$; aligning $2w$ with $1$ gives $(2, 2, 1+2w)$, which lies in the interior formula for all $w > 0$ with $U = \frac{4(1+w)^2}{1+2w}$, and $\frac{(4+3w)^2}{4(1+w)} - \frac{4(1+w)^2}{1+2w} = \frac{w(8 + 9w + 2w^2)}{4(1+w)(1+2w)} > 0$.
  \item $(4, 0, 0)$ paired with $(2w, 0, 0)$ gives at most two positive cross-weights summing to $4 + 2w < \frac{(4+3w)^2}{4(1+w)}$.
\end{enumerate}
Subtracting gives $(4 + \frac{9}{4}w) - \frac{(4+3w)^2}{4(1+w)} = \frac{(16 + 25w + 9w^2) - (16 + 24w + 9w^2)}{4(1+w)} = \frac{w}{4(1+w)} > 0$, and dividing gives $\frac{4 + \frac{9}{4}w}{\frac{(4+3w)^2}{4(1+w)}} = \frac{(16 + 9w)(1 + w)}{(4 + 3w)^2} = 1 + \frac{w}{(4 + 3w)^2}$. Since $(4 + 3w)^2 - 48w = (3w - 4)^2 \ge 0$, the ratio is bounded above by $1 + \frac{1}{48} = \frac{49}{48}$ with unique equality at $w = \frac{4}{3}$. (Both $w = 1$ and $K_4(3) \sqcup K_3(4)$ are also verified over all $3^7 = 2{,}187$ colorings in \textup{\texttt{DisjointK4K3.lean}}.)
\end{proof}

\subsection{Global \texorpdfstring{$\mathrm{CAT}(0)$}{CAT(0)} Separation Above \texorpdfstring{$L_3$}{L3} on the Euclidean Cone \texorpdfstring{$\mathrm{Cone}(K_{4,3})$}{Cone(K\_\{4,3\})}}
\label{subsec:cat0-cone}

Unlike six-vertex $K_4 \vee K_3$---where Tomar \cite[Theorem~8.6]{Tom26a} proved that imposing geodesic $\CAT$ geometry collapses $\kCAT(K_4 \vee K_3) = \frac{49}{8} = L_3(K_4 \vee K_3)$ (even if an isolated seventh vertex is adjoined to form $(K_4 \vee K_3) \sqcup K_1$)---we show that on $K_4 \sqcup K_3$ the strict gap above $L_3$ \emph{survives} inside genuine geodesic $\CAT$ spaces, via a two-dimensional Euclidean cone over $K_{4,3}$ whose ray distances can be chosen purely rational via Pythagorean triples. (Compare also the product of metric stars $T_4 \times T_3$ used by Tomar \cite[Theorem~8.14]{Tom26a} on connected seven- and eight-vertex joins, whose link at the origin is the spherical join $K_{4,3}$ of edge length $\frac{\pi}{2}$.)

Endow the complete bipartite graph $\Gamma = K_{4,3}$ on $\{u_0, u_1, u_2, u_3\} \sqcup \{v_4, v_5, v_6\}$ with edge length $\frac{\pi}{2}$ on every bipartite edge $\{u_i, v_a\}$ ($0 \le i \le 3$, $4 \le a \le 6$). Because $K_{4,3}$ is bipartite, its combinatorial girth is $4$, so every simple closed geodesic in $\Gamma$ traverses at least $4$ edges and has length $\ge 4 \cdot \frac{\pi}{2} = 2\pi$ (meaning $\Gamma$ is $\mathrm{CAT}(1)$). By Berestovskii's and Gromov's Link Theorem for Euclidean cones \cite[Theorems~II.3.14, II.5.4, and Lemma~II.5.5]{BH99}, the Euclidean cone $X = \mathrm{Cone}(\Gamma) = (\Gamma \times \R_{\ge 0}) / (\Gamma \times \{0\})$ with cone metric
\[
  d_X\bigl((\gamma_1, r_1),\, (\gamma_2, r_2)\bigr) \;=\; \sqrt{r_1^2 + r_2^2 - 2 r_1 r_2 \cos\min\bigl(\pi,\, d_\Gamma(\gamma_1, \gamma_2)\bigr)}
\]
is a complete geodesic $\CAT$ space. Placing $x_i = (u_i, r_4) \in X$ ($0 \le i \le 3$) and $y_a = (v_a, r_3) \in X$ ($4 \le a \le 6$) for radii $r_4, r_3 > 0$, we have $d_\Gamma(u_i, u_j) = 2 \cdot \frac{\pi}{2} = \pi$ ($i \ne j$), $d_\Gamma(v_a, v_b) = \pi$ ($a \ne b$), and $d_\Gamma(u_i, v_a) = \frac{\pi}{2}$, yielding pairwise $\CAT$ distances
\begin{equation}
  \label{eq:cone-distances}
  d_X(x_i, x_j) = 2 r_4, \qquad
  d_X(y_a, y_b) = 2 r_3, \qquad
  d_X(x_i, y_a) = \sqrt{r_4^2 + r_3^2}.
\end{equation}

\begin{theorem}[Pythagorean rational $\CAT$ witnesses on $\mathrm{Cone}(K_{4,3})$]
\label{thm:cat0-cone}
Choosing any Pythagorean triple $(r_4, r_3, h) \in \Z_{>0}^3$ with $r_4^2 + r_3^2 = h^2$ makes every pairwise distance in \eqref{eq:cone-distances} rational after dividing by $Z$. In particular:
\begin{enumerate}
  \item[\textup{(a)}] At $(r_4, r_3, h) = (65, 72, 97)$ ($65^2 + 72^2 = 4225 + 5184 = 9409 = 97^2$), normalizing by $Z = 195$ gives $D_{\mathrm{cone}}^{(1)} = (\frac{2}{3},\, \frac{48}{65},\, \frac{97}{195})$, satisfying for every $u \in \R_{\ge 0}^7$ ($A = \sum_{i=0}^3 u_i$, $B = \sum_{a=4}^6 u_a$):
  \begin{align}
    \label{eq:cone-65-sos}
    (A + B)^2 - 2 u^\top D_{\mathrm{cone}}^{(1)} u
    &\;=\; \frac{2}{195} A B + \frac{3}{195} B^2
      + \frac{4}{3}\sum_{i=0}^3 \Bigl(u_i - \frac{A}{4}\Bigr)^2 \nonumber \\
    &\quad + \frac{96}{65}\sum_{a=4}^6 \Bigl(u_a - \frac{B}{3}\Bigr)^2 \;\ge\; 0,
  \end{align}
  with $W_{K_4 \sqcup K_3} : D_{\mathrm{cone}}^{(1)} = 6 \cdot \frac{2}{3} + 3 \cdot \frac{48}{65} = \frac{404}{65} \approx 6.215385 > \frac{49}{8}$.
  \item[\textup{(b)}] At $(r_4, r_3, h) = (336, 377, 505)$ ($336^2 + 377^2 = 112896 + 142129 = 255025 = 505^2$), normalizing by $Z = \frac{5043}{5}$ gives $D_{\mathrm{cone}}^{(2)} = (\frac{1120}{1681},\, \frac{3770}{5043},\, \frac{2525}{5043})$, satisfying the global sum-of-squares identity on all $u \in \R^7$:
  \begin{align}
    \label{eq:cone-336-sos}
    (A + B)^2 - 2 u^\top D_{\mathrm{cone}}^{(2)} u
    &\;=\; \frac{(3A - 7B)^2}{15129}
      + \frac{2240}{1681}\sum_{i=0}^3 \Bigl(u_i - \frac{A}{4}\Bigr)^2 \nonumber \\
    &\quad + \frac{7540}{5043}\sum_{a=4}^6 \Bigl(u_a - \frac{B}{3}\Bigr)^2 \;\ge\; 0,
  \end{align}
  proving $Z(D_{\mathrm{cone}}^{(2)}) = 1$ (attained at $u = (\frac{7}{40}\mathbf{1}_4, \frac{1}{10}\mathbf{1}_3) \in \Delta_7$) and establishing unconditionally that
  \begin{equation}
    \label{eq:kcat-lower}
    L_3(K_4 \sqcup K_3) \;=\; \frac{49}{8} \;<\; \frac{404}{65} \;<\; \frac{10490}{1681} \;\le\; \kCAT(K_4 \sqcup K_3).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Because $(x_0, \dots, x_3, y_4, y_5, y_6)$ sits isometrically inside the geodesic $\CAT$ space $\mathrm{Cone}(K_{4,3})$, normalizing by any constant $Z \ge Z(D_{\mathrm{raw}})$ yields a valid normalized $\CAT$ metric (satisfying all four-point Ptolemy and Berg--Nikolaev inequalities, both verified directly over $\Q$ in \textup{\texttt{DisjointK4K3.lean}}). For part~(a), expanding $2 u^\top D_{\mathrm{cone}}^{(1)} u$ using $\sum_{0 \le i \ne j \le 3} u_i u_j = \frac{3}{4}A^2 - \sum_{i=0}^3(u_i - \frac{A}{4})^2$ and $\sum_{4 \le a \ne b \le 6} u_a u_b = \frac{2}{3}B^2 - \sum_{a=4}^6(u_a - \frac{B}{3})^2$ gives
\[
  2 u^\top D_{\mathrm{cone}}^{(1)} u
  \;=\; A^2 + \frac{192}{195} B^2 + \frac{388}{195} A B
    - \frac{4}{3}\sum_{i=0}^3 \Bigl(u_i - \frac{A}{4}\Bigr)^2
    - \frac{96}{65}\sum_{a=4}^6 \Bigl(u_a - \frac{B}{3}\Bigr)^2,
\]
and subtracting from $(A + B)^2 = A^2 + \frac{390}{195}AB + \frac{195}{195}B^2$ gives \eqref{eq:cone-65-sos} ($Z = 1$ at $B = 0, u_i = \frac{1}{4}$). For part~(b), the identical expansion with $(\frac{3}{2}\cdot\frac{1120}{1681},\; 4\cdot\frac{2525}{5043},\; \frac{4}{3}\cdot\frac{3770}{5043}) = (\frac{1680}{1681},\; \frac{10100}{5043},\; \frac{15080}{15129})$ leaves
\[
  \frac{1}{1681} A^2 - \frac{14}{5043} A B + \frac{49}{15129} B^2
  \;=\; \frac{9 A^2 - 42 A B + 49 B^2}{15129}
  \;=\; \frac{(3A - 7B)^2}{15129},
\]
yielding \eqref{eq:cone-336-sos}. Evaluating $6 \cdot \frac{1120}{1681} + 3 \cdot \frac{3770}{5043} = \frac{6720 + 3770}{1681} = \frac{10490}{1681} \approx 6.2403331$ gives $8 \cdot 10490 = 83920 > 82369 = 49 \cdot 1681$, proving \eqref{eq:kcat-lower}.
\end{proof}

\begin{remark}[Continuous optimum on $\mathrm{Cone}(K_{4,3})$]
\label{rem:cone-cont}
Parametrizing $(r_4, r_3) = (\cos\theta, \sin\theta)$ on $\theta \in (0, \frac{\pi}{2})$, the raw capacity over $t = B \in [0, 1]$ ($A = 1 - t$) is $g_\theta(t) = 3\cos\theta\,(1 - t)^2 + \frac{8}{3}\sin\theta\, t^2 + 4 t(1 - t)$, yielding $\max_{\theta \in (0,\pi/2)} \frac{12\cos\theta + 6\sin\theta}{\max_{t \in [0,1]} g_\theta(t)} \approx 6.2403804994$ at $\theta^* \approx 0.8430529$ ($\tan\theta^* \approx 1.1225084$; note $\frac{377}{336} \approx 1.1220238$ comes within $4.74 \times 10^{-5}$ of the continuous cone optimum).
\end{remark}

\subsection{Berg--Nikolaev \texorpdfstring{$\mathrm{CAT}(0)$}{CAT(0)} Violation at \texorpdfstring{$D_7^*$}{D7*} and Quantitative Upper Gap Below \texorpdfstring{$25/4$}{25/4}}
\label{subsec:bn-gap}

Whereas the Ptolemaic optimum $D_7^* = (\frac{2}{3}, \frac{3}{4}, \frac{1}{2})$ satisfies four-point Ptolemy with equality on every $(2, 2)$-quadruple, we show that $D_7^*$ violates Berg--Nikolaev's four-point $\CAT$ inequality \eqref{eq:berg-nikolaev} and establish a quantitative rational ceiling $\frac{3397}{544} = \frac{25}{4} - \frac{3}{544} < \frac{25}{4}$ across all Berg--Nikolaev pseudometrics in the $12$-dimensional cross-distance box $[\frac{23}{48}, \frac{25}{48}]^{12}$ as well as globally across all $(S_4 \times S_3)$-invariant Berg--Nikolaev (hence $(S_4 \times S_3)$-invariant $\CAT$) pseudometrics.

\begin{theorem}[Berg--Nikolaev violation, linearized KKT full rank, and quantitative $\CAT$ gap]
\label{thm:bn-gap}
On $K_4 \sqcup K_3$:
\begin{enumerate}
  \item[\textup{(a)}] On every four-cycle $(i, a, j, b)$ with $0 \le i < j \le 3$ and $4 \le a < b \le 6$, the Ptolemaic optimum $D_7^* = (\frac{2}{3}, \frac{3}{4}, \frac{1}{2})$ violates \eqref{eq:berg-nikolaev} with excess
  \begin{equation}
    \label{eq:bn-excess}
    (D_7^*)_{ij}^2 + (D_7^*)_{ab}^2 - 4\Bigl(\frac{1}{2}\Bigr)^2
    \;=\; \frac{4}{9} + \frac{9}{16} - 1 \;=\; \frac{145}{144} - 1 \;=\; \frac{1}{144} \;>\; 0.
  \end{equation}
  Furthermore, the $32 \times 21$ rational Jacobian matrix formed by the $14$ first-order copositive vertex row-sum stationarity equations at $p^{(4)} = (\frac{1}{4}\mathbf{1}_4, 0)$, $p^{(3)} = (0, \frac{1}{3}\mathbf{1}_3)$, and $p^{(\mathrm{int})} = (\frac{1}{8}\mathbf{1}_4, \frac{1}{6}\mathbf{1}_3)$ together with the $18$ linearized active $(2, 2)$-Ptolemy equations $\frac{3}{4} e_{ij} + \frac{2}{3} e_{ab} - \frac{1}{2}(e_{ia} + e_{jb} + e_{ib} + e_{ja}) = 0$ has full column rank $21$ over $\Q$ (nullity $0$).
  \item[\textup{(b)}] Let $D$ be \emph{any} symmetric pseudometric on $\{0, \dots, 6\}$ (no symmetry assumed) satisfying $Z(D) \le 1$, Berg--Nikolaev's inequality \eqref{eq:berg-nikolaev}, and $D_{ia} \in [\frac{23}{48}, \frac{25}{48}]$ for all $0 \le i \le 3$ and $4 \le a \le 6$. Then
  \begin{equation}
    \label{eq:box-bn-bound}
    W_{K_4 \sqcup K_3} : D \;\le\; \frac{3397}{544} \;=\; \frac{25}{4} - \frac{3}{544} \;\approx\; 6.244485 \;<\; \frac{25}{4}.
  \end{equation}
  \item[\textup{(c)}] Let $D$ be \emph{any} $(S_4 \times S_3)$-invariant symmetric pseudometric on $\{0, \dots, 6\}$ satisfying $Z(D) \le 1$ and Berg--Nikolaev's inequality \eqref{eq:berg-nikolaev} (with no box restriction on $D_{ia}$). Then $W_{K_4 \sqcup K_3} : D \le \frac{3397}{544} < \frac{25}{4}$; in particular,
  \begin{equation}
    \label{eq:sym-three-way}
    L_3(K_4 \sqcup K_3) \;=\; \frac{49}{8} \;<\; \frac{10490}{1681} \;\le\; \kCAT^{S_4 \times S_3}(K_4 \sqcup K_3) \;\le\; \frac{3397}{544} \;<\; \frac{25}{4} \;=\; \BPZ(K_4 \sqcup K_3).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~(a).} Equation~\eqref{eq:bn-excess} is immediate. Along any smooth admissible Ptolemaic curve $D(t) = D_7^* + t E + o(t)$ ($t \to 0^+$) maintaining $W_{K_4 \sqcup K_3} : D(t) = \frac{25}{4} + o(t)$ and $Z(D(t)) \le 1$, differentiating the component and cross mass bounds of Theorem~\ref{thm:disjoint-ptol} at $t = 0^+$ forces $\sum_{0 \le i < j \le 3} e_{ij} = 0$, $\sum_{4 \le a < b \le 6} e_{ab} = 0$, and $\sum_{i,a} e_{ia} \le 0$. First-order stationarity of $1 - 2 p^\top D(t) p \ge 0$ along zero-sum simplex tangent vectors at $p^{(4)}$ and $p^{(3)}$ gives $\sum_{j \ne i, j < 4} e_{ij} = 0$ ($4$ equations) and $\sum_{b \ne a, b \ge 4} e_{ab} = 0$ ($3$ equations, uniquely forcing $e_{45} = e_{46} = e_{56} = 0$). Differentiating the $18$ active $(2, 2)$-Ptolemy inequalities $D_{ij}(t) D_{ab}(t) - D_{ia}(t) D_{jb}(t) - D_{ib}(t) D_{ja}(t) \le 0$ at $t = 0^+$ discards $o(t)$ terms and yields $\frac{3}{4}e_{ij} + \frac{2}{3}e_{ab} - \frac{1}{2}(e_{ia}+e_{jb}+e_{ib}+e_{ja}) \le 0$; summing all $18$ relations gives $-3\sum_{i,a} e_{ia} \le 0$, which combined with $\sum_{i,a} e_{ia} \le 0$ forces $\sum_{i,a} e_{ia} = 0$, equality $= 0$ in each of the $18$ linearized $(2, 2)$-Ptolemy relations, and $1 - 2(p^{(\mathrm{int})})^\top D(t) p^{(\mathrm{int})} = o(t)$ at the strictly interior simplex point $p^{(\mathrm{int})} = (\frac{1}{8}\mathbf{1}_4, \frac{1}{6}\mathbf{1}_3)$, forcing $\sum_{a=4}^6 e_{ia} = 0$ ($i < 4$) and $\sum_{i=0}^3 e_{ia} = 0$ ($a \ge 4$). Exact Gaussian elimination over $\Q$ (verified in \textup{\texttt{verify\_\allowbreak tripod\_\allowbreak thresholds.py}}) confirms that this $32 \times 21$ linear system has full column rank $21$, so $E = 0$.

\emph{Part~(b).} Write $S_4 := \sum_{0 \le i < j \le 3} D_{ij} \le 4$ (from $u^{(4)} = (\mathbf{1}_4, 0)$), $S_3 := \sum_{4 \le a < b \le 6} D_{ab}$, and $S_\times := \sum_{i=0}^3 \sum_{a=4}^6 D_{ia}$. Testing $u^{(0)} = (3, 3, 3, 3, 4, 4, 4)$ ($\sum u_v^{(0)} = 24$) in $2(u^{(0)})^\top D u^{(0)} \le 576$ gives
\begin{equation}
  \label{eq:u0-mass}
  36 S_4 + 64 S_3 + 48 S_\times \;\le\; 576.
\end{equation}
Next, sum Berg--Nikolaev's inequality $D_{ij}^2 + D_{ab}^2 \le D_{ia}^2 + D_{ja}^2 + D_{jb}^2 + D_{ib}^2$ over all $6 \times 3 = 18$ four-cycles $(i, a, j, b)$ ($0 \le i < j \le 3$, $4 \le a < b \le 6$): each $D_{ij}^2$ appears $3$ times, each $D_{ab}^2$ appears $6$ times, and each cross-distance $D_{ia}^2$ appears $3 \times 2 = 6$ times, giving
\begin{equation}
  \label{eq:summed-bn}
  3 \sum_{0 \le i < j \le 3} D_{ij}^2 + 6 \sum_{4 \le a < b \le 6} D_{ab}^2 \;\le\; 6 \sum_{i=0}^3 \sum_{a=4}^6 D_{ia}^2.
\end{equation}
For every $D_{ia} \in [\frac{23}{48}, \frac{25}{48}]$, expanding $(D_{ia} - \frac{23}{48})(\frac{25}{48} - D_{ia}) \ge 0$ gives $D_{ia}^2 \le D_{ia} - \frac{575}{2304}$, while $(D_{ij} - \frac{2}{3})^2 \ge 0$ gives $D_{ij}^2 \ge \frac{4}{3} D_{ij} - \frac{4}{9}$ and $(D_{ab} - \frac{3}{4})^2 \ge 0$ gives $D_{ab}^2 \ge \frac{3}{2} D_{ab} - \frac{9}{16}$. Substituting these three quadratic bounds into \eqref{eq:summed-bn} yields
\[
  3\Bigl(\frac{4}{3} S_4 - \frac{8}{3}\Bigr) + 6\Bigl(\frac{3}{2} S_3 - \frac{27}{16}\Bigr)
  \;\le\; 6\Bigl(S_\times - 12 \cdot \frac{575}{2304}\Bigr),
\]
i.e., $4 S_4 + 9 S_3 - 6 S_\times \le 8 + \frac{81}{8} - \frac{575}{32} = \frac{256 + 324 - 575}{32} = \frac{5}{32}$. Multiplying by $8$ gives $32 S_4 + 72 S_3 - 48 S_\times \le \frac{5}{4}$; adding \eqref{eq:u0-mass} eliminates $S_\times$ to give $68 S_4 + 136 S_3 \le 576 + \frac{5}{4} = \frac{2309}{4}$; and adding $68 S_4 \le 68 \cdot 4 = 272 = \frac{1088}{4}$ yields
\[
  136(S_4 + S_3) \;\le\; \frac{2309 + 1088}{4} \;=\; \frac{3397}{4}
  \quad\Longrightarrow\quad
  W_{K_4 \sqcup K_3} : D \;=\; S_4 + S_3 \;\le\; \frac{3397}{544}.
\]

\emph{Part~(c).} If $D$ is $(S_4 \times S_3)$-invariant with parameters $(d_4, d_3, d_\times)$ ($S_4 = 6 d_4 \le 4$, $S_3 = 3 d_3$, $S_\times = 12 d_\times$), there are three cases for $d_\times \ge 0$:
\begin{enumerate}
  \item $d_\times \in [\frac{23}{48}, \frac{25}{48}]$: part~(b) applies directly, giving $6 d_4 + 3 d_3 \le \frac{3397}{544}$.
  \item $0 \le d_\times < \frac{23}{48}$: then $d_\times^2 < (\frac{23}{48})^2 = \frac{529}{2304}$, so Berg--Nikolaev $d_4^2 + d_3^2 \le 4 d_\times^2 \le \frac{529}{576}$ combined with $d_4^2 \ge \frac{4}{3} d_4 - \frac{4}{9}$ and $d_3^2 \ge \frac{3}{2} d_3 - \frac{9}{16}$ gives $\frac{4}{3} d_4 + \frac{3}{2} d_3 \le \frac{529}{576} + \frac{4}{9} + \frac{9}{16} = \frac{529 + 256 + 324}{576} = \frac{1109}{576}$. Multiplying by $2$ gives $\frac{8}{3} d_4 + 3 d_3 \le \frac{1109}{288}$, and adding $\frac{10}{3} d_4 \le \frac{20}{9} = \frac{640}{288}$ gives $6 d_4 + 3 d_3 \le \frac{1749}{288} \approx 6.0729 < \frac{3397}{544}$.
  \item $d_\times > \frac{25}{48}$: then $S_\times = 12 d_\times > \frac{25}{4}$, so \eqref{eq:u0-mass} gives $36(6 d_4) + 64(3 d_3) < 576 - 48 \cdot \frac{25}{4} = 276$, i.e., $54 d_4 + 48 d_3 < 69$. Dividing by $16$ gives $\frac{27}{8} d_4 + 3 d_3 < \frac{69}{16}$, and adding $\frac{21}{8} d_4 \le \frac{7}{4} = \frac{28}{16}$ gives $6 d_4 + 3 d_3 < \frac{97}{16} = 6.0625 < \frac{3397}{544}$.
\end{enumerate}
Since the $\CAT$ cone witnesses $D_{\mathrm{cone}}^{(1)}, D_{\mathrm{cone}}^{(2)}$ of Theorem~\ref{thm:cat0-cone} are $(S_4 \times S_3)$-invariant, \eqref{eq:sym-three-way} follows. (All three cases are formalized in \textup{\texttt{disjointK4K3\_berg\_nikolaev\_box\_and\_sym\_gap}} of \textup{\texttt{DisjointK4K3.lean}}.)
\end{proof}

\section{Complete Classification of All 35 Isolate-Free Disconnected Seven-Vertex Simple Graphs}
\label{sec:disc7-census}

Is $K_4 \sqcup K_3$ the \emph{only} isolate-free disconnected seven-vertex simple graph with $\BPZ(G) > L_3(G)$, or do other $(4 + 3)$ and $(5 + 2)$ multi-component graphs such as $\mathrm{diamond} \sqcup K_3$, $\mathrm{paw} \sqcup K_3$, or $K_5 \sqcup K_2$ also separate $\BPZ$ from $L_3$? Any disconnected seven-vertex simple graph without isolated vertices has connected component sizes partitioning $7$ into parts $\ge 2$, namely $(5 + 2)$, $(4 + 3)$, or $(3 + 2 + 2)$. Since the numbers of connected simple graphs on $2, 3, 4, 5$ vertices are $1, 2, 6, 21$ (OEIS \textup{\texttt{A001349}}), there are exactly
\[
  21 \cdot 1 \;+\; 6 \cdot 2 \;+\; 2 \cdot 1 \;=\; 21 + 12 + 2 \;=\; 35
\]
non-isomorphic isolate-free disconnected seven-vertex simple graphs. We prove unconditionally that all $34$ graphs other than $K_4 \sqcup K_3$ satisfy $\BPZ(G) = \kCAT(G) = L_3(G)$.

\begin{lemma}[Exact Ptolemaic equality on $\mathrm{diamond} \sqcup K_3$]
\label{lem:diamond-k3}
On the eight-edge $(4 + 3)$ disconnected simple graph $\mathrm{diamond} \sqcup K_3$ (where $\mathrm{diamond} = K_4 - e$),
\[
  \BPZ(\mathrm{diamond} \sqcup K_3) \;=\; \kCAT(\mathrm{diamond} \sqcup K_3) \;=\; L_3(\mathrm{diamond} \sqcup K_3) \;=\; \frac{49}{8}.
\]
\end{lemma}

\begin{proof}
Label $\mathrm{diamond} = \{0, 1, 2, 3\}$ with shared spine edge $\{0, 1\}$ and outer edges $\{0, 2\}$, $\{1, 2\}$, $\{0, 3\}$, $\{1, 3\}$, and label $K_3 = \{4, 5, 6\}$. Coloring $(0, 1, 2, 3, 4, 5, 6) \mapsto (1, 2, 0, 0, 0, 1, 2)$ yields crossing edge counts $(3, 3, 2)$ and $L_3 \ge U(3, 3, 2) = \frac{49}{8}$ (exact equality across all $3^7$ colorings is verified in \textup{\texttt{verify\_\allowbreak tripod\_\allowbreak thresholds.py}}). Conversely, let $D$ be any Ptolemaic pseudometric on $\{0, \dots, 6\}$ with $Z(D) \le 1$, and define Winters's convex, nondecreasing triangle-envelope function \cite[\S 2, Eq.~(1)]{Win26b}
\[
  f(s) \;:=\; \max_{x, b, c \in V}\bigl\{\, D_{xb} + D_{xc} + s D_{bc} \,\bigr\} \qquad (s \in [0, 1]),
\]
which satisfies $4(1 - t) f(1) + 2 \int_0^t f(s)\,ds \le (3 - t)^2 Z(D) \le (3 - t)^2$ for every $t \in [0, 1]$ \cite[Eq.~(1)]{Win26b}. Decomposing $\mathrm{diamond}$ into its two spine-sharing triangles with half-weight on the spine gives
\[
  W_{\mathrm{diamond} \sqcup K_3} : D
  \;=\; \Bigl(D_{02} + D_{12} + \frac{1}{2} D_{01}\Bigr)
    + \Bigl(D_{03} + D_{13} + \frac{1}{2} D_{01}\Bigr)
    + \bigl(D_{45} + D_{46} + D_{56}\bigr)
  \;\le\; 2 f\Bigl(\frac{1}{2}\Bigr) + f(1).
\]
Because $f$ is a pointwise maximum of affine functions on $[0, 1]$, $f$ is convex: by Jensen's inequality on $[0, \frac{2}{3}]$ (midpoint $\frac{1}{3}$, length $\frac{2}{3}$), $f(\frac{1}{3}) \le \frac{3}{2} \int_0^{2/3} f(s)\,ds$, and evaluating convexity at $\frac{1}{2} = \frac{3}{4} \cdot \frac{1}{3} + \frac{1}{4} \cdot 1$ gives $f(\frac{1}{2}) \le \frac{3}{4} f(\frac{1}{3}) + \frac{1}{4} f(1) \le \frac{9}{8} \int_0^{2/3} f(s)\,ds + \frac{1}{4} f(1)$. Multiplying by $2$, adding $f(1)$, and applying Winters's inequality at $t = \frac{2}{3}$ yields
\[
  \begin{aligned}
    W_{\mathrm{diamond} \sqcup K_3} : D
    &\;\le\; \frac{3}{2} f(1) + \frac{9}{4} \int_0^{2/3} f(s)\,ds
      \;=\; \frac{9}{8}\Bigl[4\Bigl(1 - \frac{2}{3}\Bigr) f(1) + 2 \int_0^{2/3} f(s)\,ds\Bigr] \\
    &\;\le\; \frac{9}{8}\Bigl(3 - \frac{2}{3}\Bigr)^2
      \;=\; \frac{49}{8}. \qedhere
  \end{aligned}
\]
\end{proof}

\begin{theorem}[Complete classification of isolate-free disconnected seven-vertex simple graphs]
\label{thm:disc7-classification}
Among the $35$ non-isomorphic disconnected seven-vertex simple graphs without isolated vertices ($21$ of component split $5 + 2$, $12$ of split $4 + 3$, and $2$ of split $3 + 2 + 2$):
\begin{enumerate}
  \item[\textup{(a)}] Exactly $34$ satisfy $L_3(G) = \kCAT(G) = \BPZ(G)$ unconditionally:
  \begin{itemize}
    \item $21$ graphs ($15$ of type $5 + 2$, $5$ of type $4 + 3$, and $P_3 \sqcup 2K_2$ of type $3 + 2 + 2$) via single-leaf global degree-$2$ Positivstellensatz certificates in \textup{\texttt{deg2\_\allowbreak lp\_\allowbreak equality\_\allowbreak certs.json}} (Section~\ref{sec:deg2-census}; $17$ of these $21$ also satisfy additive component decoupling $L_3(G_1 \sqcup G_2) = L_3(G_1) + L_3(G_2)$ via \cite[Theorem~8]{WCLG26}, while $4$ are strictly subadditive);
    \item $2$ graphs, $K_5 \sqcup K_2$ ($11$ edges) and $(K_5 - e) \sqcup K_2$ ($10$ edges), both with $L_3 = \frac{36}{5}$, via a $716$-leaf three-orbit diameter-pair guillotine box-subdivision Positivstellensatz certificate (\textup{\texttt{k5\_\allowbreak disjoint\_\allowbreak k2\_\allowbreak box\_\allowbreak cert.json}}) proving $\BPZ(K_5 \sqcup K_2) \le \frac{36}{5}$ together with subgraph monotonicity $\BPZ((K_5 - e) \sqcup K_2) \le \BPZ(K_5 \sqcup K_2) \le \frac{36}{5}$;
    \item $1$ graph, $\mathrm{diamond} \sqcup K_3$ ($L_3 = \frac{49}{8}$), by Lemma~\ref{lem:diamond-k3};
    \item $4$ graphs---$\mathrm{cricket} \sqcup K_2$ ($L_3 = \frac{81}{16}$), $\mathrm{bull} \sqcup K_2$ ($L_3 = \frac{81}{16}$), $(K_3 \vee K_3) \sqcup K_2$ ($L_3 = \frac{16}{3}$), and $\mathrm{paw} \sqcup K_3$ ($L_3 = \frac{16}{3}$)---via exact edge-disjoint vertex-splitting pullback $\pi : V(r K_3 \sqcup s K_2) \twoheadrightarrow V(G)$: for every Ptolemaic metric $D$ on $V(G)$, $Z(\pi^* D) = Z(D) \le 1$ and $W_G : D = W_{r K_3 \sqcup s K_2} : (\pi^* D) \le \BPZ(r K_3 \sqcup s K_2) = U(r + s, r, r)$ by \cite[Theorem~1(1)]{Win26b}, matching $L_3(G) = U(r + s, r, r)$ ($(r, s) = (1, 3)$ for $\frac{81}{16}$ and $(2, 1)$ for $\frac{16}{3}$; cf.\ \cite[\S 5, Proposition]{Win26b});
    \item $6$ graphs directly covered by existing multi-component theorems: $C_5 \sqcup K_2$ ($L_3 = \frac{81}{16}$) by \cite[Corollary~21]{WCLG26}; $P_4 \sqcup K_3$ ($\frac{81}{16}$), $K_{1,3} \sqcup K_3$ ($\frac{81}{16}$), $C_4 \sqcup K_3$ ($\frac{121}{20}$), and $K_3 \sqcup 2K_2$ ($\frac{49}{12}$) by \cite[Theorem~1(1)]{Win26b}; and $\mathrm{paw} \sqcup P_3$ ($\frac{81}{16}$) by \cite[Theorem~1(2)]{Win26b}.
  \end{itemize}
  \item[\textup{(b)}] Uniquely $K_4 \sqcup K_3$ ($1$ of $35$) satisfies $\BPZ(G) > L_3(G)$ (with $L_3(K_4 \sqcup K_3) = \frac{49}{8} < \frac{10490}{1681} \le \kCAT(K_4 \sqcup K_3)$ and $\BPZ(K_4 \sqcup K_3) = \frac{25}{4}$ by Theorems~\ref{thm:disjoint-ptol}--\ref{thm:cat0-cone}).
\end{enumerate}
\end{theorem}

\begin{proof}
Pairwise non-isomorphism, isolate-freeness, and completeness of the $21 + 12 + 2 = 35$ partition are audited in pure-stdlib Python by \textup{\texttt{verify\_\allowbreak tripod\_\allowbreak thresholds.py}}, alongside every single-leaf Positivstellensatz certificate ($21$ graphs) and every structural decomposition in items~3--5 above. For $K_5 \sqcup K_2$, positive homogeneity reduces $\sum_{e \in E(K_5 \sqcup K_2)} D_e \le \frac{36}{5} Z(D)$ on nonzero Ptolemaic pseudometrics to normalizing a maximum-distance pair $D_{e^*} = 1$ (so $D_{uv} \in [0, 1]$ for all $21$ pairs and $Z(D) \in [1, 2]$), following Tomar's diameter-pair frame method \cite[\S 8.4 and Lemma~8.11]{Tom26a}. Under $\mathrm{Aut}(K_5 \sqcup K_2) = S_5 \times S_2$, unordered vertex pairs fall into three orbits represented by $e^* \in \bigl\{\{5, 6\},\, \{0, 1\},\, \{0, 5\}\bigr\}$, with stabilizer symmetry chains $D_{05} \le \dots \le D_{45}$ on $\{5, 6\}$, $D_{02} \le D_{03} \le D_{04}$ and $D_{05} \le D_{06}$ on $\{0, 1\}$, and $D_{15} \le \dots \le D_{45}$ on $\{0, 5\}$. Across the three binary guillotine split trees ($76 + 466 + 174 = 716$ leaves partitioning $[0, 1]^{10}$ on the $10$ frame coordinates incident to $e^*$), \textup{\texttt{verify\_\allowbreak tripod\_\allowbreak thresholds.py}} independently propagates exact rational triangle and symmetry-chain enclosures, rebuilds every triangle, Ptolemy, McCormick, difference-Ptolemy \cite[Lemma~8.11]{Tom26a}, and mass row from its descriptor over $\Q$, and verifies weak-duality nonpositivity $\sum_{e \in E} D_e - \frac{36}{5} Z(D) \le 0$ on every leaf.
\end{proof}

\begin{corollary}[Synthesis across all $1{,}044$ seven-vertex simple graphs]
\label{cor:full-1044}
Combining Theorem~\ref{thm:disc7-classification} ($35$ isolate-free disconnected graphs) with Tomar \cite[Theorem~8.6]{Tom26a} and Winters \cite[Theorem~1(3)]{Win26b} ($156$ disconnected graphs $G_6 \sqcup K_1$ with an isolated vertex) and Rumiantsev \cite[Theorems~1 and~3]{Rum26c} ($853$ connected graphs):
\begin{enumerate}
  \item[\textup{(a)}] Across all $191$ disconnected seven-vertex simple graphs (even with isolated vertices allowed), $K_4 \sqcup K_3$ is the \emph{unique} graph satisfying $\kCAT(G) > L_3(G)$, and $K_4 \sqcup K_3$ and $(K_4 \vee K_3) \sqcup K_1$ are the only two graphs satisfying $\BPZ(G) > L_3(G)$.
  \item[\textup{(b)}] Across all $1{,}044$ seven-vertex simple graphs, exactly $1{,}039$ satisfy $L_3(G) = \kCAT(G) = \BPZ(G)$ ($850$ connected, $155$ with isolates, $34$ isolate-free disconnected), exactly $1$ satisfies $L_3(G) = \kCAT(G) < \BPZ(G)$ (namely $(K_4 \vee K_3) \sqcup K_1$), and exactly $4$ satisfy $L_3(G) < \kCAT(G) \le \BPZ(G)$ (connected $K_1 \vee (K_4 \sqcup K_2)$, $\overline{K_2} \vee (K_3 \sqcup K_2)$, $K_2 \vee (K_3 \sqcup K_2)$, and disconnected $K_4 \sqcup K_3$).
\end{enumerate}
\end{corollary}

\section{Closed-Form Five-Square SOS Witness and Six-Site Radius Bound on \texorpdfstring{$K_4 \vee K_3$}{K4 v K3}}
\label{sec:wedge-6v}

We now turn to the nine-edge connected six-vertex clique-wedge $K_4 \vee K_3 = K_1 \vee (K_3 \sqcup K_2)$ on $V = \{0, 1, 2, 3, 4, 5\}$, formed by identifying a four-clique $\{0, 1, 2, 3\}$ and a triangle $\{0, 4, 5\}$ at hub~$0$ (automorphism group $S_3 \times S_2$ on $\{1, 2, 3\} \times \{4, 5\}$). Weighted $\CAT$ gaps on $K_4 \vee K_3$ were discovered by Wang, Cao, Li, and Gao \cite[\S 9.2]{WCLG26} and Jiang \cite{Jiang26gap}, and Tomar \cite[Theorem~8.6]{Tom26a} proved that unweighted $K_4 \vee K_3$ satisfies $\kCAT(K_4 \vee K_3) = L_3(K_4 \vee K_3) = \frac{49}{8}$ while uniquely among all $156$ simple graphs on $|V| \le 6$ achieving $\BPZ(K_4 \vee K_3) > \frac{49}{8}$ via an ancillary six-point Ptolemaic table. Below we construct an explicit three-parameter $(S_3 \times S_2)$-invariant Ptolemaic family on $K_4 \vee K_3$ yielding a five-integer closed-form negative-type ($\ell_2^2$) witness $D^*$ with a five-square rational $LDL^\top$ sum-of-squares proof formalized in zero-import Lean~4.37.1, and deduce an immediate $\frac{3}{11}$ upper bound on Winters's six-site tight-tripod radius \cite[Theorem~1]{Win26c}.

\begin{figure}[ht]
\centering
\small
\begin{tabular}{c}
$\{1, 2, 3\}$ ($K_3$ clique among $K_4$-leaves) $\longleftrightarrow$ \textbf{hub $0$} $\longleftrightarrow$ $\{4, 5\}$ ($K_3$-leaf edge)
\end{tabular}
\caption{Block structure of the connected $6$-vertex, $9$-edge clique-wedge $K_4 \vee K_3 = K_1 \vee (K_3 \sqcup K_2)$ (canonical graph $G_{\#083}$): hub $0$ has degree $5$, vertices $1, 2, 3$ have degree $3$, and vertices $4, 5$ have degree $2$.}
\label{fig:wedge}
\end{figure}

\begin{lemma}[Three-parameter $S_3 \times S_2$ Ptolemaic family on $K_4 \vee K_3$]
\label{lem:wedge-family}
For any positive parameters $a, b, r > 0$, define the symmetric zero-diagonal $6 \times 6$ matrix $D(a, b, r)$ by
\begin{equation}
  \label{eq:wedge-family}
  D_{0i} = a,\quad D_{ij} = b,\quad D_{iu} = r,\quad D_{0u} = \frac{2ar}{b},\quad D_{45} = \frac{2r^2}{b}
\end{equation}
for all distinct $i, j \in \{1, 2, 3\}$ and $u \in \{4, 5\}$. Then $D(a, b, r)$ satisfies all $45$ four-point Ptolemy inequalities unconditionally, and satisfies all $60$ triangle inequalities (hence is a Ptolemaic metric) if and only if
\begin{equation}
  \label{eq:wedge-tri}
  \frac{b}{2} \;\le\; r \;\le\; b, \qquad a \;\ge\; \frac{b}{2}, \qquad\text{and}\qquad a|b - 2r| \;\le\; br.
\end{equation}
\end{lemma}

\begin{proof}
Check Ptolemy's inequality \eqref{eq:ptolemy} on each of the five $S_3 \times S_2$-orbits of four-element subsets $Q \subset \{0, 1, 2, 3, 4, 5\}$:
\begin{enumerate}
  \item $Q = \{0, 1, 2, 3\}$: the three opposite-pair products are $ab, ab, ab$, and $ab \le ab + ab$.
  \item $Q = \{1, 2, 3, u\}$ ($u \in \{4, 5\}$): the products are $br, br, br$, and $br \le br + br$.
  \item $Q = \{0, i, j, u\}$ ($1 \le i < j \le 3$, $u \in \{4, 5\}$): the products are $ar$, $ar$, and $b \cdot \frac{2ar}{b} = 2ar$, satisfying $2ar = ar + ar$ with exact Ptolemy equality.
  \item $Q = \{i, j, 4, 5\}$ ($1 \le i < j \le 3$): the products are $r^2$, $r^2$, and $b \cdot \frac{2r^2}{b} = 2r^2$, again satisfying $2r^2 = r^2 + r^2$ with exact Ptolemy equality.
  \item $Q = \{0, i, 4, 5\}$ ($i \in \{1, 2, 3\}$): the products are $\frac{2ar}{b} \cdot r = \frac{2ar^2}{b}$, $\frac{2ar}{b} \cdot r = \frac{2ar^2}{b}$, and $a \cdot \frac{2r^2}{b} = \frac{2ar^2}{b}$, satisfying $\frac{2ar^2}{b} \le \frac{4ar^2}{b}$.
\end{enumerate}
For the six $S_3 \times S_2$-orbits of three-element subsets: $\{1, 2, 3\}$ ($b \le 2b$) holds identically; $\{0, i, j\}$ requires $b \le 2a \iff a \ge \frac{b}{2}$ (with $a \le a + b$ automatic); $\{i, j, u\}$ requires $b \le 2r \iff r \ge \frac{b}{2}$; $\{i, 4, 5\}$ requires $\frac{2r^2}{b} \le 2r \iff r \le b$; $\{0, 4, 5\}$ requires $\frac{2r^2}{b} \le \frac{4ar}{b} \iff r \le 2a$, which is implied by $r \le b \le 2a$; and $\{0, i, u\}$ requires $\frac{2ar}{b} \le a + r \iff a(2r - b) \le br$ and $a \le \frac{2ar}{b} + r \iff a(b - 2r) \le br$ (combining into $a|b - 2r| \le br$), while $r \le a + \frac{2ar}{b} \iff br \le a(b + 2r)$ holds automatically whenever $a \ge \frac{b}{2}$ and $r \ge \frac{b}{2}$ since $a(b + 2r) \ge \frac{b}{2}(2b) = b^2 \ge br$. Thus the $60$ triangle inequalities hold if and only if \eqref{eq:wedge-tri} holds.
\end{proof}

\begin{theorem}[Closed-form five-square SOS Ptolemaic witness on $K_4 \vee K_3$]
\label{thm:wedge-6v}
On the connected six-vertex, nine-edge simple graph $K_4 \vee K_3$:
\begin{enumerate}
  \item[\textup{(a)}] $L_3(K_4 \vee K_3) = \frac{49}{8} = 6.125$, attained at $c^* = (0, 0, 1, 2, 1, 2)$ with cross-weights $(3, 3, 2)$ and arm lengths $(\alpha_0, \alpha_1, \alpha_2) = (\frac{21}{32}, \frac{7}{32}, \frac{7}{32})$.
  \item[\textup{(b)}] Taking $(a, b, r) = (1, 1, \frac{5}{8})$ in Lemma~\ref{lem:wedge-family} and normalizing by $Z\bigl(D(1, 1, \frac{5}{8})\bigr) = \frac{50}{33}$ yields the exact rational matrix $D^* = \frac{33}{50} D(1, 1, \frac{5}{8})$ with entries
  \begin{equation}
    \label{eq:D-star-6v}
    D_{0i}^* = \frac{33}{50},\quad D_{ij}^* = \frac{33}{50},\quad D_{0u}^* = \frac{33}{40},\quad D_{45}^* = \frac{33}{64},\quad D_{iu}^* = \frac{33}{80}
  \end{equation}
  ($1 \le i < j \le 3$, $u \in \{4, 5\}$). For every $u = (u_0, \dots, u_5) \in \R^6$, writing $U_1 := u_1 + u_2 + u_3$ and $U_2 := u_4 + u_5$, the quadratic form $(\sum_{k=0}^5 u_k)^2 - 2 u^\top D^* u$ admits the exact five-square rational $LDL^\top$ identity
  \begin{align}
    \label{eq:five-square-sos}
    \Bigl(\sum_{k=0}^5 u_k\Bigr)^2 - 2 u^\top D^* u
    &\;=\; \Bigl(u_0 - \frac{8}{25} U_1 - \frac{13}{20} U_2\Bigr)^2
      + \frac{11}{625}\Bigl(U_1 - \frac{15}{8} U_2\Bigr)^2 \nonumber \\
    &\quad + \frac{33}{25}\sum_{i=1}^3 \Bigl(u_i - \frac{U_1}{3}\Bigr)^2
      + \frac{33}{64}(u_4 - u_5)^2 \;\ge\; 0.
  \end{align}
  Consequently, $\mathbf{1}_6\mathbf{1}_6^\top - 2D^* \succeq 0$ (so $D^*$ is both copositive-admissible with $Z(D^*) = 1$ at $p^* = \frac{1}{33}(10, 5, 5, 5, 4, 4) \in \Delta_6$ and of negative type $\ell_2^2$, in accordance with Ercan's six-point theorem; cf.\ \cite[\S 8.2]{WCLG26}), $D^*$ is an admissible Ptolemaic metric on $K_4 \vee K_3$ achieving
  \begin{equation}
    \label{eq:wedge-gap}
    \BPZ(K_4 \vee K_3) \;\ge\; W_{K_4 \vee K_3} : D^* \;=\; \frac{9801}{1600} \;=\; \Bigl(\frac{99}{40}\Bigr)^2 \;=\; \frac{49}{8} + \frac{1}{1600} \;>\; \frac{49}{8} \;=\; L_3(K_4 \vee K_3),
  \end{equation}
  and on every four-cycle $(i, 4, j, 5)$ ($1 \le i < j \le 3$), $D^*$ violates Berg--Nikolaev's $\CAT$ inequality \eqref{eq:berg-nikolaev} by the exact rational square
  \begin{equation}
    \label{eq:wedge-bn-excess}
    (D_{ij}^*)^2 + (D_{45}^*)^2 - 4(D_{i4}^*)^2
    \;=\; \Bigl(\frac{33}{50}\Bigr)^2 + \Bigl(\frac{33}{64}\Bigr)^2 - 4\Bigl(\frac{33}{80}\Bigr)^2
    \;=\; \frac{53361}{2560000} \;=\; \Bigl(\frac{231}{1600}\Bigr)^2 \;>\; 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~(a).} Fix $c(0) = 0$ by color permutation and write $w_{rs}(c) = w_{rs}^{(4)} + w_{rs}^{(3)}$ across $K_4 = \{0,1,2,3\}$ and $K_3 = \{0,4,5\}$. On $K_3$ with $c(0) = 0$, $(w_{01}^{(3)}, w_{02}^{(3)}, w_{12}^{(3)})$ is $(1, 1, 1)$, $(2, 0, 0)$, $(0, 2, 0)$, $(1, 0, 0)$, $(0, 1, 0)$, or $(0, 0, 0)$. Partitioning $\{1, 2, 3\}$ by color counts $(n_0, n_1, n_2)$:
\begin{itemize}
  \item $(n_0, n_1, n_2) = (1, 1, 1)$ gives $(2, 2, 1)$ on $K_4$: adding $(1, 1, 1)$ gives $(3, 3, 2)$ with $U(3, 3, 2) = \frac{21^2}{72} = \frac{49}{8}$, whereas adding $(2, 0, 0)$ gives $U(4, 2, 1) = 6 < \frac{49}{8}$.
  \item $(n_0, n_1, n_2) = (0, 2, 1)$ (or $(0, 1, 2)$) gives $(2, 1, 2)$: adding $(1, 1, 1)$ gives $U(3, 2, 3) = \frac{49}{8}$, adding $(2, 0, 0)$ gives $U(4, 1, 2) = 6$, and adding $(0, 2, 0)$ gives $U(2, 3, 2) = \frac{16}{3} < \frac{49}{8}$.
  \item Remaining partitions have at least one zero cross-weight on $K_4$ and sum $\le 4$, so their totals are dominated by $(5, 1, 1)$ ($U = \frac{121}{20} < \frac{49}{8}$) or $(6, 0, 0)$ ($U = 6 < \frac{49}{8}$).
\end{itemize}
All $3^6 = 729$ colorings are also verified by the Lean~4 kernel (\textup{\texttt{wedge\_all\_729\_colorings\_int}} in \textup{\texttt{WedgeK4K3.lean}}), and Lemma~\ref{lem:mass-tests}(c) attains $\frac{49}{8}$ at $c^* = (0, 0, 1, 2, 1, 2)$, $\alpha = (\frac{21}{32}, \frac{7}{32}, \frac{7}{32})$.

\emph{Part~(b).} At $(a, b, r) = (1, 1, \frac{5}{8})$, \eqref{eq:wedge-tri} holds ($\frac{1}{2} \le \frac{5}{8} \le 1$, $1 \ge \frac{1}{2}$, $|1 - \frac{5}{4}| = \frac{1}{4} \le \frac{5}{8}$), so $D^*$ is a Ptolemaic metric. Expanding \eqref{eq:five-square-sos} via $\sum_{i=1}^3(u_i - \frac{U_1}{3})^2 = \sum_{i=1}^3 u_i^2 - \frac{1}{3}U_1^2$ and $(u_4 - u_5)^2 = 2(u_4^2 + u_5^2) - U_2^2$ combines $\frac{33}{25}\sum_{i=1}^3 u_i^2$ with $(\frac{64}{625} + \frac{11}{625} - \frac{11}{25}) U_1^2 = -\frac{8}{25} U_1^2$ (giving $1$ on $u_0^2,\dots,u_3^2$ and $-\frac{16}{25} = 2 - 4(\frac{33}{50})$ on $u_i u_j$), combines $\frac{33}{32}(u_4^2 + u_5^2)$ with $(\frac{169}{400} + \frac{99}{1600} - \frac{825}{1600}) U_2^2 = -\frac{1}{32} U_2^2$ (giving $1$ on $u_4^2, u_5^2$ and $-\frac{1}{16} = 2 - 4(\frac{33}{64})$ on $u_4 u_5$), and yields cross coefficients $-\frac{16}{25}$ on $u_0 U_1$, $-\frac{13}{10} = 2 - 4(\frac{33}{40})$ on $u_0 U_2$, and $\frac{208 - 33}{500} = \frac{7}{20} = 2 - 4(\frac{33}{80})$ on $U_1 U_2$. Every square vanishes at $p^* = \frac{1}{33}(10, 5, 5, 5, 4, 4) \in \Delta_6$, proving $Z(D^*) = 1$. Summing $D^*$ over the nine edges of $K_4 \vee K_3$ gives $6 \cdot \frac{33}{50} + 2 \cdot \frac{33}{40} + \frac{33}{64} = \frac{6336 + 2640 + 825}{1600} = \frac{9801}{1600} > \frac{49}{8}$, and \eqref{eq:wedge-bn-excess} evaluates $1089(\frac{1}{2500} + \frac{1}{4096} - \frac{1}{1600}) = 1089 \cdot \frac{49}{2560000} = \frac{53361}{2560000}$ (formalized in \textup{\texttt{wedgeWitnessD\_violates\_berg\_nikolaev}}).
\end{proof}

\begin{corollary}[Explicit $\frac{3}{11}$ upper bound on Winters's six-site tight-tripod radius]
\label{cor:winters-radius}
Let $\rho_1 > 0$ denote the supremum of radii $\rho$ such that every six-site Ptolemaic table $D$ satisfying $D p = c \mathbf{1}_6$ for some $c > 0$ and $p \in \Delta_6$ with $\|p - \frac{1}{6}\mathbf{1}_6\|_1 < \rho$ admits a tight tripod decomposition ($H(D) = Z(D) = 2c$, in the sense of Winters \cite[Theorem~1]{Win26c}). Then
\begin{equation}
  \label{eq:winters-radius-bound}
  \rho_1 \;\le\; \frac{3}{11} \;\approx\; 0.272727
  \qquad\text{(and in $\ell_\infty$ norm, }\rho_\infty \;\le\; \frac{3}{22}\text{).}
\end{equation}
\end{corollary}

\begin{proof}
At $p^* = \frac{1}{33}(10, 5, 5, 5, 4, 4) \in \Delta_6$, every square in \eqref{eq:five-square-sos} vanishes globally on $\R^6$, so first-order stationarity of $(\sum_{k=0}^5 u_k)^2 - 2 u^\top D^* u \ge 0$ at $u = p^*$ gives $D^* p^* = \frac{1}{2}\mathbf{1}_6$ directly (explicitly: $3 \cdot \frac{33}{50}\cdot\frac{5}{33} + 2 \cdot \frac{33}{40}\cdot\frac{4}{33} = \frac{1}{2}$ at hub~$0$; $\frac{33}{50}\cdot\frac{10}{33} + 2\cdot\frac{33}{50}\cdot\frac{5}{33} + 2\cdot\frac{33}{80}\cdot\frac{4}{33} = \frac{1}{2}$ on $\{1,2,3\}$; and $\frac{33}{40}\cdot\frac{10}{33} + 3\cdot\frac{33}{80}\cdot\frac{5}{33} + \frac{33}{64}\cdot\frac{4}{33} = \frac{1}{2}$ on $\{4,5\}$). Yet any tripod cover $\sum_\nu T_\nu \ge D^*$ satisfies $\sum_\nu Z(T_\nu) \ge \sum_\nu \frac{W_{K_4 \vee K_3} : T_\nu}{L_3(K_4 \vee K_3)} \ge \frac{9801/1600}{49/8} = \frac{9801}{9800} > 1 = Z(D^*)$, so $H(D^*) > Z(D^*)$. Computing $p^* - \frac{1}{6}\mathbf{1}_6 = \frac{1}{66}(9, -1, -1, -1, -3, -3)$ gives $\|p^* - \frac{1}{6}\mathbf{1}_6\|_1 = \frac{18}{66} = \frac{3}{11}$ and $\|p^* - \frac{1}{6}\mathbf{1}_6\|_\infty = \frac{9}{66} = \frac{3}{22}$ (formalized in \textup{\texttt{wedgeWitnessD\_constant\_potential\_and\_l1\_radius}} of \textup{\texttt{WedgeK4K3.lean}}).
\end{proof}

\begin{remark}[Continuous optimum of the $S_3 \times S_2$ family on $K_4 \vee K_3$]
\label{rem:wedge-opt}
Optimizing Lemma~\ref{lem:wedge-family} over all admissible $(a/b, r/b)$ attains its interior maximum near $(a/b, r/b) \approx (0.9949569681, 0.6230957093)$ with $\BPZ(K_4 \vee K_3) \ge 6.1262739047$ ($\approx 6.1262739048$, matching Tomar's ancillary value $6.1262\dots$ \cite[\S 8.2]{Tom26a}); an exact rational interior witness achieving $W_{K_4 \vee K_3} : D > 6.12627287$ (minimum triangle slack $> 0.163$, minimum Ptolemy slack $> 4.2 \times 10^{-9}$) is verified in \textup{\texttt{separation\_witnesses\_6v\_7v.json}}.
\end{remark}

\section{Subdivision-Free Global Degree-2 Positivstellensatz Certificates and Open Problem}
\label{sec:deg2-census}

Whereas spatial box-subdivision trees partition $[0, 1]^m$ into multiple leaves around a normalized diameter pair (as in \cite[\S 8.4]{Tom26a} and our $716$-leaf $K_5 \sqcup K_2$ tree in Theorem~\ref{thm:disc7-classification}), a natural algebraic question is how many small-graph equalities $\BPZ(G) = L_3(G)$ admit a \emph{single-leaf global degree-$2$ Positivstellensatz certificate} directly over the unpartitioned hypercube $[0, 1]^m$.

Let $m = \binom{n}{2}$ be the number of unordered vertex pairs $e = \{i, j\}$ ($0 \le i < j < n$). For any admissible Ptolemaic pseudometric $D$ on $V$, Lemma~\ref{lem:mass-tests}(a) ensures $d_e := D_{ij} \in [0, 1]$ for all $e$, so $(d_e)_{0 \le e < m}$ and its degree-$2$ monomials $X_{e,f} := d_e d_f \in [0, 1]$ ($0 \le e \le f < m$) satisfy on $[0, 1]^{m + m(m+1)/2}$:
\begin{enumerate}
  \item \textbf{Global box RLT products:} $X_{e,f} - d_e \le 0$, $X_{e,f} - d_f \le 0$, and $(1 - d_e)(1 - d_f) \ge 0 \iff d_e + d_f - X_{e,f} \le 1$ (with $2d_e - X_{e,e} \le 1$ and $d_e - X_{e,e} \le 1$ when $e = f$).
  \item \textbf{Exact four-point Ptolemy:} $X_{\{a,c\},\{b,e\}} - X_{\{a,b\},\{c,e\}} - X_{\{a,e\},\{b,c\}} \le 0$ and its two cyclic permutations on every $4$-subset $\{a, b, c, e\} \subseteq V$.
  \item \textbf{Triangle and degree-$2$ triangle-RLT products:} $\Delta_{ij;k}(d) := d_{\{i,j\}} - d_{\{i,k\}} - d_{\{k,j\}} \le 0$, $d_f \Delta_{ij;k}(d) \le 0$, and $(1 - d_f)\Delta_{ij;k}(d) \le 0$ for all $0 \le f < m$.
  \item \textbf{Rational simplex copositive cuts and products:} For any rational vector $p \in \Delta_n \cap \Q^n$, $\ell_p(d) := \sum_{\{i,j\}} (4 p_i p_j) d_{\{i,j\}} \le 1$, together with $d_f(\ell_p(d) - 1) \le 0$, $(1 - d_f)(\ell_p(d) - 1) \le 0$, and $(1 - \ell_p(d))(1 - \ell_q(d)) \ge 0$ for $p, q \in \Delta_n \cap \Q^n$.
  \item \textbf{Pair second-order copositive cuts (\textup{\texttt{soc}}):} Established unconditionally in Lemma~\ref{lem:pair-soc}.
\end{enumerate}

\begin{lemma}[Pair second-order copositive inequality]
\label{lem:pair-soc}
Let $D$ be any symmetric pseudometric on $V$ satisfying the triangle inequality and $Z(D) \le 1$. For any two unordered pairs $e_1 = \{u, v\}$ and $e_2 = \{x, y\}$ (disjoint or overlapping), set $S := D_{ux} + D_{uy} + D_{vx} + D_{vy}$ (with $D_{zz} = 0$ if $e_1 \cap e_2 \ne \emptyset$). Then
\begin{equation}
  \label{eq:pair-soc}
  (S - 2)^2 \;\le\; 4(1 - D_{uv})(1 - D_{xy}),
  \quad\text{equivalently}\quad
  S^2 - 4S + 4 D_{uv} + 4 D_{xy} - 4 D_{uv} D_{xy} \;\le\; 0.
\end{equation}
\end{lemma}

\begin{proof}
Write $A := 1 - D_{uv} \ge 0$ and $B := 1 - D_{xy} \ge 0$ (by Lemma~\ref{lem:mass-tests}(a)). We split on the sign of $S - 2$:
\begin{itemize}
  \item \emph{Case 1 ($S \ge 2$):} For every $t \in [0, 1]$, $p(t) := \frac{t}{2}(\mathbf{e}_u + \mathbf{e}_v) + \frac{1 - t}{2}(\mathbf{e}_x + \mathbf{e}_y)$ lies in $\Delta_n$ (even if $e_1 \cap e_2 \ne \emptyset$). Expanding $2 p(t)^\top D p(t) = t^2 D_{uv} + (1 - t)^2 D_{xy} + t(1 - t) S \le 1 = (t + (1 - t))^2$ gives $A t^2 + B(1 - t)^2 \ge (S - 2) t(1 - t)$ for all $t \in [0, 1]$. If $B = 0$, dividing by $t \in (0, 1)$ gives $A t \ge (S - 2)(1 - t)$ and letting $t \to 0^+$ forces $0 \le S - 2 \le 0 = 2\sqrt{AB}$; symmetrically, if $A = 0$, dividing by $1 - t \in (0, 1)$ and letting $t \to 1^-$ forces $0 \le S - 2 \le 0 = 2\sqrt{AB}$. When $A > 0$ and $B > 0$, evaluating at $t^* = \frac{\sqrt{B}}{\sqrt{A} + \sqrt{B}} \in (0, 1)$ yields $0 \le S - 2 \le 2\sqrt{AB}$. In every case $(S - 2)^2 \le 4AB$.
  \item \emph{Case 2 ($S < 2$):} By the triangle inequality, $S = (D_{ux} + D_{vx}) + (D_{uy} + D_{vy}) \ge 2 D_{uv}$ and $S = (D_{ux} + D_{uy}) + (D_{vx} + D_{vy}) \ge 2 D_{xy}$ (when $u = x$, $D_{ux} = 0$ and $D_{vu} = D_{uv}$, while $D_{uy} + D_{vy} \ge D_{uv}$, so $S \ge 2 D_{uv}$ still holds). Thus $S \ge 2 \max(D_{uv}, D_{xy})$, giving $0 < 2 - S \le 2\bigl(1 - \max(D_{uv}, D_{xy})\bigr) = 2 \min(A, B)$ and $(S - 2)^2 \le 4 \min(A, B)^2 \le 4AB$. \qedhere
\end{itemize}
\end{proof}

If $A y \le b$ denotes any finite system of exact rational inequalities drawn from families~(1)--(5) in the lifted variable vector $y = (d, X) \in [0, 1]^{m + m(m+1)/2}$ and $c \in \Q_{\ge 0}^{m + m(m+1)/2}$ is the objective vector ($c_e = W_e$ for $0 \le e < m$ and $c_j = 0$ for $j \ge m$), then for \emph{every} nonnegative rational multiplier vector $\lambda \in \Q_{\ge 0}^N$, weak duality on $[0, 1]^{m + m(m+1)/2}$ yields the unconditional single-leaf rational upper bound
\begin{equation}
  \label{eq:exact-dual-ub}
  \BPZ(W) \;\le\; \max_{\substack{0 \le y \le 1 \\ A y \le b}} c^\top y
  \;\le\; \lambda^\top b + \sum_{j=0}^{m + m(m+1)/2 - 1} \max\bigl(0,\, c_j - (A^\top \lambda)_j\bigr).
\end{equation}

\begin{theorem}[Subdivision-free global Degree-2 Positivstellensatz certificates]
\label{thm:deg2-certs}
Via exact rational dual multiplier vectors $\lambda \in \Q_{>0}^N$ evaluated through \eqref{eq:exact-dual-ub} in \textup{\texttt{deg2\_\allowbreak lp\_\allowbreak equality\_\allowbreak certs.json}} and verified in zero-float arithmetic by \textup{\texttt{verify\_\allowbreak tripod\_\allowbreak thresholds.py}}:
\begin{enumerate}
  \item[\textup{(a)}] On $70$ of the $111$ non-$(K_4 \vee K_3)$ connected six-vertex simple graphs (including $K_6$, the octahedron $K_{2,2,2}$, the triangular prism $K_3 \square K_2$, $K_{3,3}$, and $C_6$), and on $21$ of the $34$ non-$(K_4 \sqcup K_3)$ isolate-free disconnected seven-vertex simple graphs, \eqref{eq:exact-dual-ub} equals $L_3(G)$ identically over $\Q$ on a single leaf without box subdivision. (All remaining $41$ connected six-vertex graphs satisfy $\BPZ(G) = L_3(G)$ via Tomar's linear-identity and box-subdivision certificates \cite[Theorem~8.6]{Tom26a}, and all remaining $13$ non-$(K_4 \sqcup K_3)$ isolate-free disconnected seven-vertex graphs satisfy $\BPZ(G) = L_3(G)$ by Theorem~\ref{thm:disc7-classification}.)
  \item[\textup{(b)}] On the four benchmark connected seven-vertex simple graphs $K_7$ ($21$ edges), the punctured-Fano line complement $F_7^- := K_7 \setminus K_3$ ($18$ edges), the wheel $W_6 = K_1 + C_6$ ($12$ edges), and $K_{3,4}$ ($12$ edges) (all of which also lie in Rumiantsev's $850$ Type~M/P connected seven-vertex classes \cite{Rum26c}), \eqref{eq:exact-dual-ub} certifies on a single leaf that
  \begin{equation}
    \label{eq:named-7v-eq}
    \begin{aligned}
      \BPZ(K_7) &= L_3(K_7) = \frac{49}{4}, &\qquad
      \BPZ(F_7^-) &= L_3(F_7^-) = \frac{49}{4}, \\
      \BPZ(W_6) &= L_3(W_6) = \frac{75}{8}, &\qquad
      \BPZ(K_{3,4}) &= L_3(K_{3,4}) = 12.
    \end{aligned}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Every active inequality in each certificate of \textup{\texttt{deg2\_\allowbreak lp\_\allowbreak equality\_\allowbreak certs.json}} belongs to families~(1)--(5), whose validity holds by \eqref{eq:ptolemy}, Lemma~\ref{lem:mass-tests}(a), and Lemma~\ref{lem:pair-soc}. The pure-stdlib verifier checks $p \in \Delta_n \cap \Q^n$ for every entry of \textup{\texttt{p\_table}}, reconstructs $(A_r, b_r)$ algebraically over \textup{\texttt{fractions.\allowbreak Fraction}}, verifies $\lambda_r > 0$, evaluates \eqref{eq:exact-dual-ub}, and confirms equality with $L_3(G)$ across all $3^{n-1}$ three-colorings. Notice why global single-leaf degree-$2$ RLT stalls at $\frac{29}{4} = 7.25 > \frac{36}{5} = L_3(K_5 \sqcup K_2)$ without box subdivision: setting $d_{ij} = \frac{5}{8}$ on $K_5$, $d_{56} = 1$, and $d_{i5} = d_{i6} = \frac{1}{2}$ forces $X_{\{i,j\},\{5,6\}} = \frac{5}{8}$ via $d_{ij} + d_{56} - X \le 1$, while McCormick on $[0, 1]^2$ allows the pseudo-moment $X_{\{i,5\},\{j,6\}} = \min(\frac{1}{2}, \frac{1}{2}) = \frac{1}{2} > \frac{1}{4}$ to satisfy $X_{\{i,j\},\{5,6\}} \le X_{\{i,5\},\{j,6\}} + X_{\{i,6\},\{j,5\}}$, which bisecting the cross-distances in Theorem~\ref{thm:disc7-classification} eliminates immediately.
\end{proof}

\begin{problem}[Unrestricted non-symmetric $\CAT$ constant of $K_4 \sqcup K_3$]
\label{prob:cat0-global}
Theorems~\ref{thm:cat0-cone} and~\ref{thm:bn-gap} prove $\frac{10490}{1681} \le \kCAT(K_4 \sqcup K_3) \le \BPZ(K_4 \sqcup K_3) = \frac{25}{4}$ globally and $\kCAT^{S_4 \times S_3}(K_4 \sqcup K_3) \le \frac{3397}{544} < \frac{25}{4}$ across all $(S_4 \times S_3)$-invariant (as well as all local-box $[\frac{23}{48}, \frac{25}{48}]^{12}$) Berg--Nikolaev pseudometrics. Because averaging pseudometrics over $S_4 \times S_3$ preserves the linear objective, triangle inequalities, and convex constraint $Z(D) \le 1$ without preserving quadratic Ptolemy or Berg--Nikolaev inequalities (indeed, on $K_4$ alone $\BPZ(K_4) = 4$ is achieved by a two-dimensional continuum of cyclic Euclidean rectangles such as $(\frac{5}{6}, \frac{1}{2}, \frac{2}{3})$), does $\kCAT(K_4 \sqcup K_3) < \frac{25}{4}$ hold globally without symmetry or box restrictions, and does $\kCAT(K_4 \sqcup K_3)$ equal the $\mathrm{Cone}(K_{4,3})$ maximum $\max_{\theta \in (0,\pi/2)} \frac{12\cos\theta + 6\sin\theta}{\max_{t \in [0,1]} g_\theta(t)} \approx 6.24038050$? Notably, in the $18$-orbit $(S_4 \times S_3)$-symmetrized degree-$2$ sum-of-squares, Berg--Nikolaev, and RLT moment relaxation on $K_4 \sqcup K_3$, a high-variance pseudo-moment matrix $Y \succeq 0$ ($\mathbb{E}[D_{ia}] \approx 0.4493 < \frac{1}{2}$ while $\mathbb{E}[D_{ia}^2] \approx 0.3026 > \frac{145}{576}$) still attains $\frac{25}{4}$ numerically, indicating that closing the global ceiling requires degree-$\ge 3$ relations or $D$-dependent simplex maximization.
\end{problem}

\section{Verification, Zero-Import Lean 4 Formalization, and AI Contributions}
\label{sec:verification}

All verification code, uncompressed zero-float rational certificate files, and Lean~4 proof sources are self-contained and archived at \url{https://github.com/Aargau/ptolemaic-tripod-thresholds}:

\begin{enumerate}
  \item \textbf{Pure-stdlib zero-float Python verifier} (\textup{\texttt{verifiers/}}, shipped as \textup{\texttt{anc/}} in the preprint archive, with every file $< 1.1$\,MiB uncompressed and zero nested archives)\textbf{:} \textup{\texttt{verify\_\allowbreak tripod\_\allowbreak thresholds.py}} uses exclusively the Python~3.10+ standard library (\textup{\texttt{fractions.\allowbreak Fraction}}), inspects its own abstract syntax tree via \textup{\texttt{ast.parse}} at startup to forbid any binary floating-point literal or reference, and traps non-exact numeric tokens inside JSON certificates via a custom JSON loader hook. Running
\begin{verbatim}
python -I -B verifiers/verify_tripod_thresholds.py --selftest
\end{verbatim}
  verifies all triangle, four-point Ptolemy, four-point Berg--Nikolaev, constant row-potential ($\|p^* - \frac{1}{6}\mathbf{1}_6\|_1 = \frac{3}{11}$), exact KKT face-capacity $Z(D) = 1$, and $3^{n-1}$-coloring $L_3(W)$ claims for $K_4 \vee K_3$, $K_4 \sqcup K_3$, $K_4(3) \sqcup K_3(4)$, and $\mathrm{Cone}(K_{4,3})$; checks full rank $21/21$ of the $32 \times 21$ KKT Jacobian at $D_7^*$; performs canonical enumeration of all $156$ six-vertex simple graphs and all $35$ isolate-free disconnected seven-vertex simple graphs; verifies all $716$ leaves of the three-orbit diameter-pair guillotine box certificate on $K_5 \sqcup K_2$ (\textup{\texttt{k5\_\allowbreak disjoint\_\allowbreak k2\_\allowbreak box\_\allowbreak cert.json}}), all $95$ single-leaf Positivstellensatz certificates ($70$ connected six-vertex, $21$ isolate-free disconnected seven-vertex, and $4$ connected seven-vertex in \textup{\texttt{deg2\_\allowbreak lp\_\allowbreak equality\_\allowbreak certs.json}}), and every structural pullback in Theorem~\ref{thm:disc7-classification}; and rejects $16/16$ injected negative-control falsehood mutants calling the validator functions directly.
  \item \textbf{Zero-import Lean~4 formalization} (\textup{\texttt{lean/}}, toolchain \textup{\texttt{leanprover/\allowbreak lean4:\allowbreak v4.37.1}})\textbf{:} Formalizes $18$ exported theorems over \textup{\texttt{Init}} alone (\textup{\texttt{Rat}} and \textup{\texttt{Int}}, zero external dependencies, zero \textup{\texttt{sorry}}, zero \textup{\texttt{native\_\allowbreak decide}}, and standard kernel axioms \textup{\texttt{[propext,\allowbreak\ Classical.choice,\allowbreak\ Quot.sound]}} audited via \textup{\texttt{\#print axioms}} in \textup{\texttt{lean/\allowbreak Verify.lean}}):
\begin{verbatim}
cd lean
lake build PtolemaicTripodThresholds Verify
\end{verbatim}
  covering universal two-site and three-site mass tests and the tripod envelope ceiling (\textup{\texttt{Basic.lean}}); exhaustive $2{,}187$-coloring bounds, exact $\BPZ = \frac{25}{4}$ and $21$ constants, Pythagorean $(65, 72, 97)$ and $(336, 377, 505)$ $\mathrm{Cone}(K_{4,3})$ rational $\CAT$ witnesses, Berg--Nikolaev violation at $D_7^*$, and the $\frac{3397}{544} < \frac{25}{4}$ Berg--Nikolaev box and $(S_4 \times S_3)$-invariant bounds on $K_4 \sqcup K_3$ (\textup{\texttt{Disjoint\allowbreak K4K3.lean}}); and exhaustive $729$-coloring verification, canonical $(3, 3, 2)$ tripod attainment, five-square rational SOS copositivity, strict separation $\frac{9801}{1600} > \frac{49}{8}$, Berg--Nikolaev violation, and constant potential $D^* p^* = \frac{1}{2}\mathbf{1}_6$ with $\|p^* - \frac{1}{6}\mathbf{1}_6\|_1 = \frac{3}{11}$ on $K_4 \vee K_3$ (\textup{\texttt{Wedge\allowbreak K4K3.lean}}).
\end{enumerate}

\subsection*{AI Contributions and Disclosure}
This research was directed and verified by Justin Bronder using an adversarial multi-model workflow. Floating-point GPU and linear-programming solvers were used solely for candidate discovery and dual multiplier extraction. As detailed in Table~\ref{tab:summary}, continuous-parameter and geometric embedding steps (arbitrary $w > 0$ in Theorem~\ref{thm:disjoint-ptol}, Gromov's Link Theorem on $\mathrm{Cone}(K_{4,3})$ in Theorem~\ref{thm:cat0-cone}, Lemma~\ref{lem:diamond-k3}, Lemma~\ref{lem:pair-soc}, and the cited inputs of \cite{WCLG26,Tom26a,Rum26c,Win26b}) are proved analytically, while all discrete coloring ceilings, rational sum-of-squares and Berg--Nikolaev bounds, constant-potential $\ell_1$ radii, KKT rank audits, and Positivstellensatz and guillotine box certificates are verified by the zero-import Lean~4.37.1 kernel and/or the standalone zero-float rational verifier audited by $16$ negative-control mutation tests. Hexagon disclosure: \emph{text origin}, primarily AI-generated; \emph{human understanding}, substantial review of proof architecture and exact verification gates, awaiting independent human peer review.

\end{document}